\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.2in]{geometry}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theoremA}{Theorem}
\renewcommand{\thetheoremA}{\Alph{theoremA}}
\newtheorem{propositionA}[theoremA]{Proposition}
\newtheorem{corollaryA}[theoremA]{Corollary}
\numberwithin{equation}{section}
\newtheorem{thm}[equation]{Theorem}
\newtheorem{lem}[equation]{Lemma}
\newtheorem{prop}[equation]{Proposition}
\newtheorem{cor}[equation]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[equation]{Definition}

\newtheorem*{exampleu}{Example}
\theoremstyle{remark}
\newtheorem{rem}[equation]{Remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\U}{U}
\newcommand{\fr}[1]{\left\{#1\right\}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\N}{\operatorname{N}}
\newcommand{\cond}{\mathfrak c}
\newcommand{\cV}{\mathcal V}
\newcommand{\cG}{\mathcal G}
\newcommand{\cC}{\mathcal C}
\newcommand{\fP}{\mathfrak P}
\newcommand{\Leg}[2]{\left(\frac{#1}{#2}\right)}

\begin{document}

\title{Twisted Gauss sums in prime-power degree and the Nien--Zhang conjectures}
\author{William Johnson}
\thanks{The author is currently enrolled as a non-degree student at the University of Maryland, College Park. This research was conducted independently.}
\email{wlj1@umd.edu}
\date{December 2026}

\begin{abstract}
Nien and Zhang conjectured that, for a prime $n$, a regular character $\chi$ of $\F_{q^n}^\times$ is
determined up to Frobenius conjugacy over $\F_q$ by the Gauss sums of its twists $\chi\cdot(\sigma\circ\N)$
by the characters $\sigma$ of $\F_q^\times$. We classify, in every odd prime-power degree $n$ and over every
finite field, the pairs of regular characters with equal twisted Gauss sums: apart from relative Frobenius
conjugacy, they occur only if $q=4$ and both characters are trivial on $\F_{2^n}^\times$, or if
$(q-1)/(p^g-1)$ divides $n$ for a proper subfield $\F_{p^g}$; both kinds occur. Twists of ranks one and two
always suffice. We also decide the conjecture in every prime degree. In degree two it holds over every finite
field. In odd prime degree $n$ it holds over every prime field and whenever $q>(n-1)^2$; for characters
with equal restrictions to $\F_q^\times$ it holds over every field other than $\F_4$, and over $\F_4$ it
fails in every prime degree $n\ge5$. Additionally, we show when the valuations of the twisted Gauss sums
alone suffice.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Twisted Gauss sums and the Nien--Zhang conjectures}
Let $q=p^f$ be a power of a prime $p$, let $n\ge2$, and write $\N=\N_{\F_{q^n}/\F_q}$ and
$\Tr=\Tr_{\F_{q^n}/\F_q}$. For a nontrivial additive character $\psi$ of $\F_q$ and a character $\rho$ of
$\F_{q^n}^\times$ put
\[
 G_\psi(\rho)=\sum_{x\in\F_{q^n}^\times}\rho(x)\,\psi(\Tr x).
\]
Let $\psi_0(y)=\exp\bigl(2\pi i\Tr_{\F_q/\F_p}(y)/p\bigr)$ be the canonical additive character of $\F_q$;
every nontrivial additive character is $\psi_0(c\,\cdot)$ for a unique $c\in\F_q^\times$. Gauss sums
$G_{\psi_0}(\rho)$ are called \emph{canonical}.
A character $\chi$ of $\F_{q^n}^\times$ is \emph{regular} if $\chi,\chi^q,\dots,\chi^{q^{n-1}}$ are
distinct. Two characters $\chi_A,\chi_B$ are \emph{relatively conjugate} if their relative Frobenius orbits
over $\F_q$ coincide, that is, if $\chi_B=\chi_A^{q^i}$ for some $i$. Since $x\mapsto x^q$ preserves $\Tr$ and
$\N$, relatively conjugate characters have the same \emph{twisted Gauss sums}
\[
 G_\psi\bigl(\chi\cdot(\sigma\circ\N)\bigr),\qquad \sigma\in\widehat{\F_q^\times}.
\]
The converse problem asks whether equality of all twisted Gauss sums of two regular characters forces
relative conjugacy. By Green's parametrization \cite{Green1955} and Nien's formula \cite{Nien2017} (for
$\sigma=1$ compare Kondo's evaluation \cite{Kondo1963}), this is the $n\times1$ converse theorem for cuspidal
representations of $\mathrm{GL}_n(\F_q)$, the restriction of $\chi$ to $\F_q^\times$ being the central
character. In this paper the question is treated purely arithmetically.

Nien and Zhang \cite{NienZhang2021} conjectured that, when $n$ is prime, the twists by the characters of
$\F_q^\times$ suffice: two regular characters with the same twisted Gauss sums are relatively conjugate
(their Conjecture~2.6; Conjecture~4.1 is the case of prime fields). Their Gauss sum of $\beta$ is our
$G_\psi(\beta^{-1})$. As $(\chi\cdot(\sigma\circ\N))^{-1}=\chi^{-1}\cdot(\sigma^{-1}\circ\N)$ and
$\sigma\mapsto\sigma^{-1}$ permutes the characters of $\F_q^\times$, their twisted Gauss sums of $\chi$ are ours
of $\chi^{-1}$; as $\chi\mapsto\chi^{-1}$ commutes with Frobenius and preserves regularity and equalities
$\chi_A(c)=\chi_B(c)$, our statements hold in either normalization. Their $\psi$ is unspecified; we treat
each $\psi$ separately.
Concurrently, Li and Yuan \cite{LiYuan2026} proved Conjecture~4.1 and disproved Conjecture~2.6 over $\F_4$
(\S\ref{ss:literature}). Here we determine, for every prime $n$ and every
finite field, exactly which pairs of regular characters have the same twisted Gauss sums, and which have
twisted Gauss sums generating the same principal ideals (Theorem~\ref{thm:A}), by a short argument in
degree two (Section~\ref{sec:degreetwo}) and a classification in every odd prime-power degree $n=r^k$
(Theorem~\ref{thm:C}), the setting of most of the paper.

\subsection{Prime degree}\label{ss:primedeg}
Fix a prime $\fP$ of $\Q(\zeta_{p(q^n-1)})$ above $p$, with $v_\fP(p)=1$. Twisted Gauss sums of regular characters divide $q^n$, and their valuations do not depend on
$\psi$ (Lemma~\ref{lem:galois}).

\begin{theoremA}\label{thm:A}
Let $n$ be a prime, let $q=p^f$, let $\psi$ be a nontrivial additive character of $\F_q$,
and let $\chi_A,\chi_B$ be regular characters of $\F_{q^n}^\times$ which are not relatively conjugate.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{($n=2$.)} For every $q$ there is a character $\sigma$ of $\F_q^\times$ with
\[
 v_\fP\bigl(G_\psi(\chi_A\cdot(\sigma\circ\N))\bigr)\ne v_\fP\bigl(G_\psi(\chi_B\cdot(\sigma\circ\N))\bigr).
\]
In particular, for some $\sigma$ the twisted Gauss sums differ, and so do the principal ideals they
generate.
\item \textup{($n$ odd.)} If $q$ is prime or $q>(n-1)^2$, then for some $\sigma$ the principal ideals of $\Z[\zeta_{p(q^n-1)}]$
generated by $G_\psi(\chi_A\cdot(\sigma\circ\N))$ and $G_\psi(\chi_B\cdot(\sigma\circ\N))$ differ; in particular
the twisted Gauss sums differ.
\item \textup{($n$ odd, equal restrictions.)} If $\chi_A$ and $\chi_B$ have the same restriction to
$\F_q^\times$ and $q\ne4$, the conclusion of \textup{(ii)} holds. If $q=4$ and $n\ge5$, there are such pairs,
with any prescribed restriction, whose twisted Gauss sums agree for every $\sigma$ and every $\psi$; if
$q=4$ and $n=3$, the conclusion of \textup{(ii)} holds.
\item \textup{($n$ odd, the canonical character.)} The twisted Gauss sums of $\chi_A$ and $\chi_B$ for
$\psi_0$ agree for every $\sigma$ if and only if either $q=4$ and both characters are trivial on
$\F_{2^n}^\times$, or $(q-1)/(p^g-1)=n$ for a proper divisor $g$ of $f$ and $\chi_A,\chi_B$ form a descent
coincidence. Pairs of the first kind exist whenever $q=4$, and pairs of the second kind whenever
$(q-1)/(p^g-1)=n$ for a proper divisor $g$ of $f$.
\end{enumerate}
\end{theoremA}

Here, for $n\mid q-1$, a \emph{descent coincidence} is a pair of characters whose $n$-primary parts have
order equal to the largest power of $n$ dividing $q^n-1$, whose prime-to-$n$ parts factor through $\N$, and
which satisfy $\chi_B^n=(\chi_A^n)^{p^h}$ for some $h\ge0$ with $q-1\mid n(p^h-1)$; this is relation (D)
of \S\ref{ss:oddpp} for $n$ prime. By Theorem~\ref{thm:Cc}, the coincidences for $\psi_0(c\,\cdot)$ are exactly
those for $\psi_0$ with $\chi_A(c)=\chi_B(c)$; one direction is immediate, as
$G_{\psi_0(c\,\cdot)}(\rho)=\rho(c)^{-1}G_{\psi_0}(\rho)$ and $(\chi\cdot(\sigma\circ\N))(c)=\chi(c)\sigma(c^n)$.
So whether a coincidence for $\psi_0$ survives for $\psi_0(c\,\cdot)$ depends only on the subgroup generated by
$c$. For $c\ne1$, a pair of the first
kind survives exactly when its restrictions to $\F_4^\times$ agree (such pairs exist for $n\ge5$ by (iii),
and not for $n=3$). A descent coincidence of relatively conjugate characters (for instance $h=0$,
$\chi_B=\chi_A$) survives for every $c$; for any other, $\chi_B/\chi_A$ restricts to a character of
$\F_q^\times$ of exact order $n$, so the pair survives exactly when $c$ is an $n$-th power, and never when $c$
generates $\F_q^\times$ (Remark~\ref{rem:generator}, Corollary~\ref{cor:classsizepsi}).

Part (i) is Theorem~\ref{thm:n2}; parts (ii)--(iv) are the case $k=1$ of Theorem~\ref{thm:C} and
Corollary~\ref{fields} (Section~\ref{ss:proofA}), except that the pairs in (iii) with prescribed
restriction are due to Li and Yuan \cite{LiYuan2026}. Part (ii) is the coarse form of (iv), as the fields
$\F_q\ne\F_4$ with $(q-1)/(p^g-1)=n$ satisfy $q\le(n-1)^2$ (Proposition~\ref{prop:excfields}).

Thus Conjecture~4.1 of \cite{NienZhang2021} holds in every prime degree, even for ideals (for $n=2$, for
valuations at one prime), and Conjecture~2.6 holds in degree two. In odd prime degree it holds for $\psi_0$
over $\F_q$ exactly when $q\ne4$ and $(q-1)/(p^g-1)\ne n$ for every proper divisor $g$ of $f$; for $4<q<300$
it fails exactly at $(q,n)=(8,7)$, $(16,5)$, $(27,13)$, $(32,31)$, $(125,31)$, $(128,127)$,
and $(256,17)$. Theorem~\ref{thm:A} over $\F_{q^{n/r}}$ also decides their Conjecture~2.5 (Remark~\ref{rem:conj25}).

\begin{exampleu}[Degree three over $\F_4$]
Let $\gamma$ generate $\F_{64}^\times$ and let $\chi_a(\gamma)=e^{-2\pi ia/63}$ (so $\chi_a=\omega^{-a}$, as in
\S\ref{ss:notation}, if $\omega(\gamma)=e^{2\pi i/63}$). As $\N(\gamma)=\gamma^{21}$ generates
$\F_4^\times$, the twists of $\chi_a$ are the $\chi_{a+21\nu}$, $\nu\in\Z/3\Z$. The regular characters
$\chi_7$ and $\chi_{14}$ have distinct relative orbits $\{\chi_7,\chi_{28},\chi_{49}\}$ and
$\{\chi_{14},\chi_{56},\chi_{35}\}$ and different restrictions to $\F_4^\times$, as
$\chi_7(\gamma^{21})=e^{-2\pi i/3}$ and $\chi_{14}(\gamma^{21})=e^{-4\pi i/3}$; yet
$G_{\psi_0}(\chi_7\cdot(\sigma\circ\N))=G_{\psi_0}(\chi_{14}\cdot(\sigma\circ\N))$ for all three $\sigma$. The
reason is that each twist $\chi_{14+21\nu}$ is the image of $\chi_{7+21\nu}$ under a power of the absolute
Frobenius $\rho\mapsto\rho^2$ (the exponents $7,14,28,56,49,35$ form one orbit under doubling modulo $63$),
which preserves canonical Gauss sums (Lemma~\ref{lem:galois}(ii)); all six sums equal $8$
(Lemma~\ref{lem:f4value}). The pair is of both kinds in Theorem~\ref{thm:A}(iv). By Theorem~\ref{thm:C} it is
the only pair of distinct relative orbits of regular characters of $\F_{64}^\times$ with equal canonical
twisted Gauss sums, and it disappears for $\psi_0(c\,\cdot)$, $c\ne1$.
\end{exampleu}

\subsection{The family over \texorpdfstring{$\F_4$}{F4}}
The converse fails over $\F_4$ in every odd degree $n\ge5$, even for equal restrictions (in prime degree
also in \cite{LiYuan2026}; the sums are semiprimitive \cite{BEW1998,ADKT2026}).

\begin{propositionA}\label{f4counter}
Let $n\ge5$ be odd, and let $\theta$ be a character of $\F_{4^n}^{\times}$ of exact order $(2^n+1)/3$.
Then $\theta$ and $\theta^{-1}$ are regular, are not relatively conjugate, and are trivial on
$\F_4^\times$. For every character $\sigma$ of $\F_4^\times$ and every $c\in\F_4^\times$,
\[
 G_{\psi_0(c\,\cdot)}\bigl(\theta^{\pm1}\cdot(\sigma\circ\N)\bigr)=2^n\,\sigma(c^n)^{-1}.
\]
In particular, for $n=5$, where $\theta$ has order $11$, this contradicts Conjecture~2.6 of
\cite{NienZhang2021}.
\end{propositionA}

\subsection{Characters as fractions}\label{ss:notation}\label{ss:conventions}
From now on, except in Section~\ref{sec:degreetwo}, $n=r^k$ with $r$ an odd prime and $k\ge1$. Put
$d=q-1$, $M=q^n-1$, and $R=M/d$. For $D\ge1$ let $\U_D=(\Z/D\Z)^\times$. Fix a Teichm\"uller character $\omega$ of $\F_{q^n}^\times$, a
generator of the character group (see \S\ref{ss:stickelberger}). Every character of $\F_{q^n}^\times$ is
$\omega^{-a}$ for a unique $a\in\Z/M\Z$, and we identify it with the fraction $t=a/M\in M^{-1}\Z/\Z$.
Under this identification $\chi^q$ corresponds to $qt$, the twists $\chi\cdot(\sigma\circ\N)$ to the
$t+\nu/d$ with $\nu\in\Z/d\Z$, the restriction of $\chi$ to $\F_q^\times$ is determined by $a\bmod d$, and $\chi$ is regular exactly when the orbit of $t$ under
multiplication by $q$ has $n$ elements.

Suppose $r\mid d$. Write $d=r^\kappa e$ with $\kappa\ge1$ and $r\nmid e$.
Then $R=r^kS$ with $r\nmid S$, and the integers $P=r^{\kappa+k}$, $e$, and $S$ are pairwise coprime with
$M=ePS$ (Lemma~\ref{lem:PeS}). Accordingly every $t\in M^{-1}\Z/\Z$ has a unique decomposition
\[
 t=\frac{x}{P}+\frac{z}{e}+\frac{y}{S}\qquad(x\in\Z/P\Z,\ z\in\Z/e\Z,\ y\in\Z/S\Z).
\]
The additive order $m$ of $y/S$ is the \emph{norm order} of $t$. We say that $t$, or the corresponding
character, has \emph{descent depth} $j\in\{1,\dots,k\}$ if $x$ is a unit modulo $P$ and
$\ord_m(q)=r^{k-j}$, where $\ord_1(q)=1$. As $x/P$ and
$z/e+y/S$ are the $r$-primary and prime-to-$r$ parts of the character, depth $j$ means that the $r$-primary
part has the largest possible order $P$ and that the prime-to-$r$ part factors through the norm to
$\F_{q^{n/r^j}}$ but, if $j<k$, not through the norm to $\F_{q^{n/r^{j+1}}}$.

\emph{Conventions.} For a real number $x$, $\fr{x}=x-\lfloor x\rfloor$; for an integer $a$ and $D\ge1$,
$[a]_D$ is the least nonnegative residue of $a$ modulo $D$, and $s_p(a)$ is the sum of the base-$p$ digits of
$a\ge0$. Fractions $t$ lie in $\Q/\Z$, and identities between them hold in $\Q/\Z$; thus, for an integer
$N\ge1$, $Nt=0$ means that the denominator of $t$ divides $N$. Maps $\U_D\to\U_{D'}$ for $D'\mid D$ are reduction maps; they are surjective. A Dirichlet character
$\xi$ modulo $D$ is identified with a character of $\U_D$, $\xi(-1)$ is its parity, and $\cond(\xi)$ is its
conductor. If $D=\prod_i\ell_i^{v_i}$, the local components $\xi_i$ of $\xi$ are the characters of
$\U_{\ell_i^{v_i}}$ with $\xi=\prod_i\xi_i$ under the Chinese remainder theorem. The letter $c$ is reserved
for the scaling of the additive character.

\subsection{Odd prime-power degree}\label{ss:oddpp}
For a character $\chi$ corresponding to $t$, its \emph{twisted valuation data} are the numbers
$v_\fP\bigl(\phi_u(G_\psi(\chi\cdot(\sigma\circ\N)))\bigr)$ for all $\sigma$ and all $u\in\U_M$, where
$\phi_u\in\mathrm{Gal}(\Q(\zeta_{pM})/\Q(\zeta_p))$ maps $\zeta_M$ to $\zeta_M^u$. They do not depend on $\psi$
and, by Stickelberger's theorem, they are given by
\begin{equation}\label{val0}
 \cV_t(u,\nu)=F\bigl(u(t+\nu/d)\bigr)\quad(u\in\U_M,\ \nu\in\Z/d\Z),\qquad
 F(t)=\sum_{h=0}^{nf-1}\fr{p^ht}
\end{equation}
(Lemma~\ref{lem:stick}); here $F(a/M)=s_p([a]_M)/(p-1)$ is the valuation of $G_\psi(\omega^{-a})$. Equal twisted valuation data amount to equal ideals of twisted Gauss sums
(Lemma~\ref{lem:valdata}).

The classification uses four relations between regular characters $\chi_A,\chi_B$ (fractions $t_A,t_B$).
\begin{itemize}[leftmargin=3em]
\item[\textup{(F)}] \emph{Relative Frobenius conjugacy}: $t_B=q^it_A$ for some $i$, that is,
$\chi_A$ and $\chi_B$ are relatively conjugate.
\item[\textup{(S)}] \emph{The semiprimitive family over $\F_4$}: $q=4$ and both characters are trivial on
$\F_{2^n}^\times$, that is, $(2^n+1)t_A=(2^n+1)t_B=0$.
\item[\textup{(D)}] \emph{Descent coincidence}: $r\mid d$, the fractions $t_A,t_B$ have the same descent
depth $j\in\{1,\dots,k\}$, and for some integer $h\ge0$
\begin{equation}\label{excond}
 r^jt_B=p^h\,r^jt_A\ \text{ in }\Q/\Z,\qquad d\mid r^j(p^h-1).
\end{equation}
\item[\textup{(H)}] \emph{The exceptional half-shift over $\F_9$}: $q=9$, $r=3$, $k$ is even, $\ell=2n+1$ is
prime, and $t_A=x/8+\alpha_A/\ell$, $t_B=(x+4)/8+\alpha_B/\ell$ with $x\in\Z/8\Z$ and
$\alpha_A,\alpha_B\in\U_\ell$, and $\Leg{\alpha_B/\alpha_A}{\ell}=-1$ \textup{(}the Legendre symbol\textup{)}.
\end{itemize}
In terms of characters, \eqref{excond} says that $\chi_B^{r^j}=(\chi_A^{r^j})^{p^h}$ for a power $p^h$ that
acts trivially on $\F_q^\times$ up to $r^j$-torsion: $x^{p^h}/x\in\mu_{r^j}$ for every $x\in\F_q^\times$, which
is $d\mid r^j(p^h-1)$. Then each twist of $\chi_B$ is an absolute Frobenius conjugate of the same twist of
$\chi_A$ (Lemma~\ref{lem:lift}).

\begin{theoremA}\label{thm:C}
Let $\chi_A,\chi_B$ be regular characters of $\F_{q^n}^\times$, corresponding to $t_A,t_B$.
\begin{enumerate}[label=\textup{(\alph*)},ref=\thetheoremA(\alph*)]
\item\label{thm:val} $\chi_A$ and $\chi_B$ have the same twisted valuation data, that is,
\begin{equation}\label{val}
 F\bigl(u(t_A+\nu/d)\bigr)=F\bigl(u(t_B+\nu/d)\bigr)\qquad(u\in\U_M,\ \nu\in\Z/d\Z),
\end{equation}
if and only if at least one of the relations \textup{(F)}, \textup{(S)}, \textup{(D)}, and \textup{(H)} holds.
\item\label{main} $G_{\psi_0}(\chi_A\cdot(\sigma\circ\N))=G_{\psi_0}(\chi_B\cdot(\sigma\circ\N))$ for every
character $\sigma$ of $\F_q^\times$ if and only if at least one of the relations \textup{(F)}, \textup{(S)},
and \textup{(D)} holds.
\item\label{thm:Cc} Let $\psi=\psi_0(c\,\cdot)$ with $c\in\F_q^\times$. Then
$G_\psi(\chi_A\cdot(\sigma\circ\N))=G_\psi(\chi_B\cdot(\sigma\circ\N))$ for every character $\sigma$ of
$\F_q^\times$ if and only if this holds for $\psi_0$ and $\chi_A(c)=\chi_B(c)$.
\end{enumerate}
\end{theoremA}

In (c), the condition $\chi_A(c)=\chi_B(c)$ is automatic under relation (F), as $c^q=c$. Pairs in relation (H) have equal twisted
valuation data, but for every $\psi$ their twisted Gauss sums differ modulo a prime above $\ell$
(Proposition~\ref{prop:rigidgauss}); the smallest instance is $n=9$, $\ell=19$ (where $\ord_{19}(9)=9$). For
$k$ odd the same configuration is excluded by the valuations (Proposition~\ref{prop:rigidval}).

\begin{corollaryA}\label{fields}\label{sharp}
Let $\psi$ be a nontrivial additive character of $\F_q$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For the canonical additive character $\psi_0$, two regular characters which are not relatively
conjugate can have equal twisted Gauss sums precisely when $q=4$, or when
\[
 \frac{p^f-1}{p^g-1}=r^a\qquad\text{for some proper divisor }g\text{ of }f\text{ and some }1\le a\le k.
\]
\item If $q$ is prime, or $q>(n-1)^2$, or $q$ is odd and $q>(n-1)^{3/2}$, then two regular characters with
equal twisted valuation data are relatively conjugate; in particular, so are two regular characters with
equal twisted Gauss sums for $\psi$.
\item Consider regular characters with equal restrictions to $\F_q^\times$. If $q\ne4$, two of them with
equal twisted valuation data are relatively conjugate; in particular, so are two of them with equal twisted
Gauss sums for $\psi$. If $q=4$, two of them which are not relatively conjugate can have equal twisted Gauss
sums for $\psi$ precisely when $n\ge5$, and for $n\ge5$ such pairs exist for every $\psi$.
\end{enumerate}
\end{corollaryA}

The exceptional fields of (i) are rare and small: by Lemma~\ref{geom} the exponent $f/g$ is a prime
dividing $r-1$, which gives the bounds of (ii). Among the exceptional fields other than $\F_4$, the
bound $(n-1)^2$ is attained, for instance, at $(q,n)=(16,5)$, $(256,17)$, and $(64,9)$, and in prime degree
exactly when $n\ge5$ is a Fermat prime and $q=(n-1)^2$. In degrees $3^k$ the only exceptional fields of (i) are $\F_4$ and, when $k\ge2$,
$\F_{64}$ (Proposition~\ref{prop:excfields}).

\subsection{Twists of rank two}
Twists by characters of $\F_q^\times$ do not always suffice (Corollary~\ref{fields}(iii)), but adding twists by
regular characters of $\F_{q^2}^\times$, through $\F_{q^{2n}}$, does: for $n=r^k$, every finite field, and
every $\psi$, the ideals of twisted Gauss sums of ranks one and two determine a regular character up to
relative conjugacy (Theorem~\ref{thm:ranktwo}). Over $\F_4$, for odd $n\ge5$, each character of order five of
$\F_{16}^\times$ gives a rank-two twist separating $\theta$ from $\theta^{-1}$ (Proposition~\ref{prop:onewitness}).

\subsection{Earlier work}\label{ss:literature}
Nien and Zhang \cite{NienZhang2021} prove the converse over prime fields for $n\le5$, with Stickelberger's
theorem, the Gross--Koblitz formula \cite{GrossKoblitz1979} modulo $p^2$, and base-$p$ digits, and for $q=2$
when $2^n-1$ is a Mersenne prime. Their counterexamples over $\F_3$ in even composite degree motivate the
prime-degree conjectures, and in their appendix Yun proves the converse for arbitrary characters when
$n<1+(q-1)/(2\sqrt q)$, that is, when $q>4(n-1)^2+1$. For regular characters in odd prime-power degree,
Corollary~\ref{fields}(ii) needs only $q>(n-1)^2$, or $q>(n-1)^{3/2}$ for odd $q$, whereas Yun's bound holds
for arbitrary characters in every degree. Adrian, Diamond, Kramer, and Tam \cite{ADKT2026} treat prime fields with
$(p^n-1)/(p-1)$ prime and record untwisted coincidences coming from pure Gauss sums; Momihara
\cite{Momihara2022}, extending a criterion of Aoki \cite{Aoki2004}, decides when a power of a single Gauss sum lies in a
quadratic field, by Bernoulli-number computations related to Lemma~\ref{lem:joint}. Concurrently, Li and Yuan
\cite{LiYuan2026} prove, for primes $p$ and $n$, that the ideals of the twisted Gauss sums determine
arbitrary, not necessarily regular, characters of $\F_{p^n}^\times$ up to Frobenius conjugacy
(Conjecture~4.1), study reconstruction from few twists, and find, for prime $n\ge5$ and every restriction to
$\F_4^\times$, at least $(2^n-2)/(3n)$ regular orbits of characters trivial on $\F_{2^n}^\times$ with equal
twisted Gauss sums. The overlap with the present paper is the converse over prime fields in prime degree,
that family (including Proposition~\ref{f4counter}), and the valuation form of degree two over prime fields.
New here are the completeness of the exceptions over $\F_4$ and over all non-prime fields, which settles
Conjecture~2.6; Theorem~\ref{thm:C}, with the bounds and exceptional fields of Corollary~\ref{fields}; the
rank-two theorem; degree two over every field; and the arithmetic method.

The formula of Ye and Zelingher \cite{YZ2021} for $\mathrm{GL}_n\times\mathrm{GL}_s$ gamma factors (see also
\cite{Yang2019}), whose proof uses the local Langlands correspondence at level zero, identifies the twists of
\S\ref{sec:quadraticaux} with such gamma factors; we do not use it. Via this formula, Green's parametrization,
and Nien's formula, the converse with equal restrictions and twists of all ranks at most $\lfloor n/2\rfloor$
follows from Nien's analogue of Jacquet's conjecture \cite{Nien2014} (see
\cite{NienZhang2021,SoudryZelingher2023}) and, for $n\ge5$, the theorem of Soudry and Zelingher
\cite{SoudryZelingher2023} that cuspidal twists suffice. This covers equal restrictions for $n=2,3$ (so
Corollary~\ref{fields}(iii) for $n=3$) and the Gauss-sum form of Theorem~\ref{thm:ranktwo} with equal
restrictions for $n=5$, but not rank one for $n\ge5$, unequal restrictions, twists of ranks at most two for
$n\ge7$, or the valuation forms. In degree two the Gauss-sum form of Theorem~\ref{thm:n2} is contained in Yun's theorem for
$q\ge7$, in \cite{NienZhang2021,LiYuan2026} for $q\in\{2,3,5\}$, and in \cite{Nien2014} for equal
restrictions. A converse theorem for $\mathrm{GL}_2(\F_q)$ is classical \cite{PS1983}. The degree-two converse
over prime fields, which follows from \cite{Nien2014}, enters the study of two-dimensional representations
of Weil groups in \cite{Johnson2024}, and modulo a prime $\ell\ne p$ the $\mathrm{GL}_2\times\mathrm{GL}_1$ converse can fail for the reduced gamma factors
\cite{BGGIMZ2026}. The valuations come from Stickelberger's theorem \cite{Stickelberger1890} (see
\cite{BEW1998}). None of the converse theorems cited above is used in our proofs.

\subsection{Outline of the proof}
By Stickelberger's theorem, equal twisted Gauss sums give the identity \eqref{val}. Section~\ref{sec:prelim}
provides three tools: joint Fourier coefficients of $F$ against products of Dirichlet characters
(Lemma~\ref{lem:joint}), which are explicit multiples of $B_{1,\lambda}=\sum_{a=1}^{m}\lambda(a)\,a/m$ for
odd characters $\lambda$ modulo $m$, nonzero for primitive $\lambda$ as $L(1,\bar\lambda)\ne0$; the
distribution identity, which forbids common periods (Lemma~\ref{lem:noperiod}); and
auxiliary characters with prescribed values at $p$ and $-1$ (Lemma~\ref{lem:aux}). Sections~\ref{sec:gen}
to~\ref{sec:descent} use them to recover the norm coordinate (Lemma~\ref{gen}), to reduce the difference of
base coordinates to $0$ or $d/2$ and treat the half-shift, which over $\F_9$ gives relation (H),
to align the $r$-primary coordinate by a relative Frobenius, and to descend to lower degree.
The descent rests on the collapse identity (Lemma~\ref{lem:collapse} and \eqref{centered}): for $t$ of
descent depth $j$,
\[
 \cV_t(u,\nu)-\frac{nf}{2}=F_{r^{k-j}f}\bigl(r^ju(t+\nu/d)\bigr)-\frac{r^{k-j}f}{2},
\]
where $F_{r^{k-j}f}$ is the weight of degree $n/r^j$ (\S\ref{sec:prelim}): multiplication by $r^j$ turns the
weight of degree $n$ into one of lower degree, which sees only the twists by multiples of $r^j/d$. This is why
descent occurs and produces genuine coincidences: a power of $p$ fixing these fewer twists can relate
distinct relative orbits, as in relation (D).
Section~\ref{sec:proofs} proves the main results, Section~\ref{sec:quadraticaux} treats twists of rank two,
Section~\ref{sec:degreetwo}, independent of Sections~\ref{sec:gen} to~\ref{sec:quadraticaux}, proves the
degree-two theorem by reading the digit sums of the twists as a cyclic word, and
Section~\ref{ss:proofA} proves Theorem~\ref{thm:A}.

\subsection{Formalization}
The main results of this paper, namely Theorems~\ref{thm:A} and~\ref{thm:C}, Proposition~\ref{f4counter},
Corollary~\ref{fields}, Theorem~\ref{thm:ranktwo}, and Proposition~\ref{prop:onewitness}, are formalized in
Lean~4 with Mathlib in the repository \url{https://github.com/wlpjohnson-math/gauss-sum-converse-lean}. Some
of them are formalized relative to Stickelberger's theorem (Lemma~\ref{lem:stick}), which enters as an
explicit hypothesis. Several auxiliary statements are formalized only in part or not at all, and the
repository documentation gives a statement-by-statement correspondence with the paper.

\section{Valuations, Fourier coefficients, and periods}\label{sec:prelim}

We compute the valuation data and prove the three tools of the outline.

\subsection{Stickelberger's theorem and the valuation data}\label{ss:stickelberger}
Let $\fP$ be a prime of $\Q(\zeta_{pM})$ above $p$. Since $M=p^{nf}-1$, the residue field of
$\fP\cap\Z[\zeta_M]$ has $p^{nf}=q^n$ elements; we identify it with $\F_{q^n}$, and let
$\omega\colon\F_{q^n}^\times\to\mu_M$ be the Teichm\"uller character, $\omega(x)\equiv x\pmod\fP$. It
generates the character group of $\F_{q^n}^\times$. We normalize $v_\fP(p)=1$. The weight $F(t)$ of
\eqref{val0} is well defined on $\Q/\Z$, because each $p^h$ is an integer and $\fr{x}$ depends only on $x$
modulo $\Z$.

\begin{lem}[Stickelberger]\label{lem:stick}
For every $a\in\Z$ and every nontrivial additive character $\psi$ of $\F_q$,
\[
 v_\fP\bigl(G_\psi(\omega^{-a})\bigr)=\frac{s_p([a]_M)}{p-1}=F(a/M).
\]
\end{lem}

\begin{proof}
For $\psi=\psi_0$ the first equality is Stickelberger's theorem
\cite{Stickelberger1890}; see \cite{BEW1998,LangCyclotomic1990}. If
$\psi=\psi_0(c\,\cdot)$, then substituting $x\mapsto c^{-1}x$ gives
$G_\psi(\rho)=\rho(c)^{-1}G_{\psi_0}(\rho)$, and $\rho(c)$ is a root of unity. For the second equality let
$0\le a<M$. As $p^{nf}\equiv1\pmod M$, the base-$p$ digits of $[p^ha]_M$ are those of $a$ cyclically shifted by
$h$ places, so each digit of $a$ occurs exactly once in each position as $h$ runs over $0,\dots,nf-1$. Hence
\[
 \sum_{h=0}^{nf-1}[p^ha]_M=s_p(a)\,(1+p+\dots+p^{nf-1})=s_p(a)\,\frac{M}{p-1},
\]
and dividing by $M$ gives $F(a/M)=s_p(a)/(p-1)$.
\end{proof}

\begin{lem}\label{lem:galois}
Let $\rho$ be a character of $\F_{q^n}^\times$ and $\psi$ a nontrivial additive character of $\F_q$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $u\in\U_M$ let $\phi_u\in\mathrm{Gal}(\Q(\zeta_{pM})/\Q(\zeta_p))$ act by
$\zeta_M\mapsto\zeta_M^u$. Then $\phi_u\bigl(G_\psi(\omega^{-a})\bigr)=G_\psi(\omega^{-ua})$.
\item $G_\psi(\rho^q)=G_\psi(\rho)$, and $G_{\psi_0}(\rho^p)=G_{\psi_0}(\rho)$.
\item $G_{\psi_0(c\,\cdot)}(\rho)=\rho(c)^{-1}G_{\psi_0}(\rho)$ for $c\in\F_q^\times$.
\item If $\rho$ is nontrivial, then $G_\psi(\rho)\overline{G_\psi(\rho)}=q^n$; if $\rho$ is trivial,
$G_\psi(\rho)=-1$.
\end{enumerate}
\end{lem}

\begin{proof}
(i) The values of $\psi\circ\Tr$ lie in $\Q(\zeta_p)$ and the values of $\omega^{-a}$ are $M$-th roots of
unity. (ii) Substitute $x\mapsto x^q$, respectively $x\mapsto x^p$; the first substitution preserves
$\Tr$, and the second preserves $\psi_0\circ\Tr$ because
$\Tr_{\F_q/\F_p}(\Tr(x)^p)=\Tr_{\F_q/\F_p}(\Tr x)$. (iii) was shown in the proof of Lemma~\ref{lem:stick}.
(iv) is the classical absolute value of Gauss sums \cite{BEW1998}.
\end{proof}

In the fraction notation of \S\ref{ss:notation}, $\chi=\omega^{-a}$ corresponds to $t=a/M$, and $\chi^q$,
$\chi^p$ to $qt$, $pt$. As $\N$ is surjective, the characters $\sigma\circ\N$ are the characters trivial on
$\ker\N$, that is, the $d$ characters $\omega^{-\nu R}$ ($\nu\in\Z/d\Z$); so the twists of $\chi$ correspond to
the $t+\nu/d$. Twists of regular
characters are regular, as $(\chi\cdot(\sigma\circ\N))^{q^i}=\chi^{q^i}\cdot(\sigma\circ\N)$, so nontrivial.

\begin{defn}\label{def:valdata}
The \emph{twisted valuation data} of $t\in M^{-1}\Z/\Z$ are the values of the function
$\cV_t\colon\U_M\times\Z/d\Z\to\Q$, $\cV_t(u,\nu)=F(u(t+\nu/d))$. Two fractions $t_A,t_B$ are
\emph{valuation equivalent} if $\cV_{t_A}=\cV_{t_B}$, that is, if \eqref{val} holds.
\end{defn}

By Lemmas~\ref{lem:stick} and~\ref{lem:galois}(i), $\cV_t(u,\nu)=v_\fP\bigl(\phi_u(G_\psi(\chi\cdot(\sigma_\nu\circ\N)))\bigr)$,
where $\sigma_\nu\circ\N=\omega^{-\nu R}$. Elements of $\mathrm{Gal}(\Q(\zeta_{pM})/\Q)$ fixing $\zeta_M$
change $\psi$ into another nontrivial additive character, which multiplies the Gauss sum by a root of
unity (Lemma~\ref{lem:galois}(iii)); so $\cV_t$ records the valuations of all Galois conjugates of all
twisted Gauss sums, for any $\psi$.

\begin{lem}\label{lem:valdata}
Let $t_A=a/M$ and $t_B=b/M$ correspond to regular characters $\chi_A,\chi_B$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $G_\psi(\chi_A\cdot(\sigma\circ\N))=G_\psi(\chi_B\cdot(\sigma\circ\N))$ for all $\sigma$, for one
nontrivial $\psi$, then $t_A,t_B$ are valuation equivalent.
\item $t_A,t_B$ are valuation equivalent if and only if, for every $\sigma$, the principal ideals of
$\Z[\zeta_{pM}]$ generated by $G_\psi(\chi_A\cdot(\sigma\circ\N))$ and $G_\psi(\chi_B\cdot(\sigma\circ\N))$
coincide. This condition is the same for every nontrivial $\psi$.
\item If $t_A,t_B$ are valuation equivalent, then $a\equiv b\pmod{p-1}$.
\item Valuation equivalence is an equivalence relation. If $t_A,t_B$ are valuation equivalent, then so are
$q^it_A$ and $q^{i'}t_B$ for all $i,i'$, and so are $u_0(t_A+\nu_0/d)$ and $u_0(t_B+\nu_0/d)$ for every
$u_0\in\U_M$ and $\nu_0\in\Z/d\Z$.
\end{enumerate}
\end{lem}

\begin{proof}
(i) Apply $\phi_u$ and $v_\fP$, and use Lemmas~\ref{lem:stick} and~\ref{lem:galois}(i).
(ii) All twists are nontrivial, so by Lemma~\ref{lem:galois}(iv) each twisted Gauss sum $G$ divides $q^n$
and the ideal $(G)$ is a product of primes above $p$. The group $\U_M\cong\mathrm{Gal}(\Q(\zeta_M)/\Q)$ acts
transitively on the primes of $\Q(\zeta_M)$ above $p$, and each of them is totally ramified in
$\Q(\zeta_{pM})$; hence the primes of $\Q(\zeta_{pM})$ above $p$ are the $\phi_u^{-1}(\fP)$, and
$v_{\phi_u^{-1}\fP}(G)=v_\fP(\phi_uG)$. Thus the ideal $(G)$ determines and is determined by the values
$v_\fP(\phi_uG)$, $u\in\U_M$. Changing $\psi$ multiplies $G$ by a root of unity and does not change
$(G)$. This is the Stickelberger factorization of the Gauss-sum ideal \cite{BEW1998}.
(iii) As in \cite[Lemma~4.4]{NienZhang2021}:
by Lemma~\ref{lem:stick} at $u=1$, $\nu=0$, $s_p([a]_M)=s_p([b]_M)$, and $s_p(x)\equiv x\pmod{p-1}$;
since $p-1\mid M$ this gives $a\equiv b\pmod{p-1}$.
(iv) The first assertion is clear. For the second, $F(pt)=F(t)$ (Lemma~\ref{lem:weights}(i) below) and
$q\nu/d\equiv\nu/d$, so $\cV_{q^it}(u,\nu)=F(q^iu(t+\nu/d))=\cV_t(u,\nu)$; and
$\cV_{u_0(t+\nu_0/d)}(u,\nu)=\cV_t(uu_0,\nu_0+u_0^{-1}\nu)$, where $u_0^{-1}$ is taken modulo $d$.
\end{proof}

\subsection{Fractional-part weights}
For an integer $\Lambda\ge1$ and $T\in(p^\Lambda-1)^{-1}\Z/\Z$ put $F_\Lambda(T)=\sum_{h=0}^{\Lambda-1}\fr{p^hT}$,
so that $F=F_{nf}$. The weights $F_\Lambda$ with $\Lambda<nf$ arise after descent (Lemma~\ref{lem:collapse}).

\begin{lem}\label{lem:weights}
Let $\Lambda\ge1$ and $T\in(p^\Lambda-1)^{-1}\Z/\Z$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F_\Lambda(pT)=F_\Lambda(T)$, and $(p-1)F_\Lambda(T)=s_p\bigl([(p^\Lambda-1)T]_{p^\Lambda-1}\bigr)$.
\item If $\Lambda$ is even, $T\ne0$, and $p^{\Lambda/2}T=-T$, then $F_\Lambda(T)=\Lambda/2$.
\item \textup{(Distribution.)} If $\ell\mid p^\Lambda-1$, then
\begin{equation}\label{dist}
 \sum_{i=0}^{\ell-1}F_\Lambda(T+i/\ell)=\frac{\Lambda(\ell-1)}2+F_\Lambda(\ell T).
\end{equation}
\item If $\Lambda'\mid\Lambda$ and $(p^{\Lambda'}-1)T=0$, then $F_\Lambda(T)=(\Lambda/\Lambda')F_{\Lambda'}(T)$.
\end{enumerate}
\end{lem}

\begin{proof}
(i) As $p^\Lambda T=T$, multiplication by $p$ permutes the summands cyclically; the digit-sum formula is
proved as in Lemma~\ref{lem:stick}. (ii) The summands for $h$ and $h+\Lambda/2$ are $\fr{p^hT}$ and
$\fr{-p^hT}$, which add up to $1$ as $p^hT\ne0$, and there are $\Lambda/2$ such pairs. This is the valuation
form of Stickelberger's evaluation of semiprimitive Gauss sums \cite{BEW1998}. (iii) For every real
$x$ one has $\sum_{i=0}^{\ell-1}\fr{x+i/\ell}=\fr{\ell x}+(\ell-1)/2$, the distribution relation of the first
Bernoulli function. Apply this with $x=p^hT$ (as $p\nmid\ell$, $i\mapsto p^hi$ permutes $\Z/\ell\Z$) and
sum over $h$. By Lemma~\ref{lem:stick}, \eqref{dist} is the valuation form of the Hasse--Davenport
product formula, cf.\ \cite{LangCyclotomic1990}. (iv) Since $p^{\Lambda'}T=T$, the summands are periodic in $h$ with period
$\Lambda'$.
\end{proof}

\subsection{Joint Fourier coefficients}\label{ss:joint}
For a Dirichlet character $\lambda$ modulo $C$ put
$B_{1,\lambda}=C^{-1}\sum_{v=1}^{C}\lambda(v)\,v$. If $\lambda$ is primitive and odd, then
$B_{1,\lambda}\ne0$: indeed $L(0,\lambda)=-B_{1,\lambda}$, and for odd primitive $\lambda$ the functional
equation relates $L(0,\lambda)$ to $L(1,\bar\lambda)\ne0$ \cite{Washington1997}.

\begin{lem}[Joint coefficients]\label{lem:joint}
Let $C_1,\dots,C_N$ be pairwise coprime positive integers with $C=C_1\cdots C_N$ dividing $p^\Lambda-1$.
For each $i$ let $\lambda_i$ be a primitive character modulo $C_i$ and $\beta_i\in\U_{C_i}$, and suppose
that $\lambda=\lambda_1\cdots\lambda_N$ satisfies $\lambda(p)=1$ and $\lambda(-1)=-1$. Then
\begin{equation}\label{joint}
 \sum_{w_1\in\U_{C_1}}\cdots\sum_{w_N\in\U_{C_N}}
 F_\Lambda\Bigl(\sum_{i=1}^N\frac{\beta_iw_i}{C_i}\Bigr)\prod_{i=1}^N\overline{\lambda_i}(w_i)
 =\prod_{i=1}^N\lambda_i\bigl(\beta_iC/C_i\bigr)\cdot\Lambda\,B_{1,\bar\lambda}\ \ne0 .
\end{equation}
\end{lem}

\begin{proof}
The map $(w_i)_i\mapsto Y=\sum_i\beta_iw_iC/C_i$ is a bijection $\prod_i\U_{C_i}\to\U_C$, with inverse
$w_i\equiv Y(\beta_iC/C_i)^{-1}\pmod{C_i}$, and $\sum_i\beta_iw_i/C_i=Y/C$. Hence
$\prod_i\overline{\lambda_i}(w_i)=\bar\lambda(Y)\prod_i\lambda_i(\beta_iC/C_i)$, and the left side of
\eqref{joint} is $\prod_i\lambda_i(\beta_iC/C_i)$ times $\sum_{Y\in\U_C}F_\Lambda(Y/C)\bar\lambda(Y)$.
Since $\lambda(p)=1$, the substitution $Y\mapsto p^{-h}Y$ gives
$\sum_{Y}\fr{p^hY/C}\bar\lambda(Y)=\sum_Y\fr{Y/C}\bar\lambda(Y)$ for every $h$, so
$\sum_YF_\Lambda(Y/C)\bar\lambda(Y)=\Lambda\sum_{Y\in\U_C}\fr{Y/C}\bar\lambda(Y)=\Lambda B_{1,\bar\lambda}$
(the terms with $\gcd(Y,C)>1$ vanish, and $C>1$ because $\lambda$ is odd). The product of primitive
characters to coprime moduli is primitive, so $\bar\lambda$ is primitive and odd, and
$B_{1,\bar\lambda}\ne0$.
\end{proof}

For $N=1$ this is the classical expression of the Fourier coefficients of Stickelberger exponents by Bernoulli
numbers; see \cite{Aoki2004,Momihara2022} and, concurrently, \cite[Proposition~3.1]{LiYuan2026}.

A coordinate $Z\in\Z/D\Z$ of additive order $\cond$ is written $Z=(D/\cond)w$ with $w\in\U_\cond$, so that
$Z/D=w/\cond$; the set of such $Z$ is the \emph{stratum} of order $\cond$. We apply Lemma~\ref{lem:joint}
to functions of several coordinates by restricting each to the stratum of the conductor of
its character.

\begin{defn}\label{def:detecting}
Let $D,m$ be coprime with $m>1$. A \emph{detecting pair} modulo $(D,m)$ is a pair $(\eta,\xi)$, where
$\eta$ is a character of $\U_D$ and $\xi$ is a primitive character modulo $m$, such that
\[
 \eta(p)\xi(p)=1,\qquad \eta(-1)\xi(-1)=-1 .
\]
If $\eta$ has conductor $\cond=\cond(\eta)$ and $\eta^{*}$ is the primitive character modulo $\cond$
inducing $\eta$, then $\lambda=\eta^{*}\xi$ is a primitive odd character modulo $\cond m$ with
$\lambda(p)=1$.
\end{defn}

\begin{cor}\label{cor:detect}
Let $D,m$ be coprime, $m>1$, $Dm\mid p^\Lambda-1$, $\alpha\in\U_m$, and
$\Phi(X,v)=F_\Lambda(X/D+v\alpha/m)$ for $X\in\Z/D\Z$, $v\in\U_m$. For a detecting pair $(\eta,\xi)$
with $\cond=\cond(\eta)$ put
\[
 c_\Phi(\eta,\xi)=\sum_{w\in\U_\cond}\sum_{v\in\U_m}\Phi\bigl((D/\cond)w,v\bigr)\,\overline{\eta^{*}}(w)\,\bar\xi(v).
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item $c_\Phi(\eta,\xi)=\eta^{*}(m)\,\xi(\cond)\,\xi(\alpha)\,\Lambda\,B_{1,\overline{\eta^{*}\xi}}\ne0$.
In particular $\Phi$ is not constant.
\item There is $w_0\in\U_\cond$ such that $v\mapsto\Phi((D/\cond)w_0,v)$ has a nonzero
$\xi$-coefficient.
\item If $\Phi'$ is defined with $\alpha'\in\U_m$ in place of $\alpha$, then
$c_{\Phi'}(\eta,\xi)=\xi(\alpha'/\alpha)\,c_\Phi(\eta,\xi)$.
\item If $\cond=D$ and $\beta\in\U_D$, then
$\sum_{X\in\U_D}\sum_{v}\Phi(\beta X,v)\bar\eta(X)\bar\xi(v)=\eta(\beta)\,c_\Phi(\eta,\xi)$.
\end{enumerate}
\end{cor}

\begin{proof}
(i) is Lemma~\ref{lem:joint} with $(C_1,C_2)=(\cond,m)$, $(\lambda_1,\lambda_2)=(\eta^{*},\xi)$, and
$(\beta_1,\beta_2)=(1,\alpha)$, using $(D/\cond)w/D=w/\cond$. If $\Phi$ were constant, then $c_\Phi$
would be a multiple of $\sum_{v\in\U_m}\bar\xi(v)=0$. (ii) and (iii) follow from (i). (iv) Substitute
$X\mapsto\beta^{-1}X$.
\end{proof}

\begin{lem}[Orthogonality]\label{lem:orth}
Let $m',m''$ divide $N$, let $\xi$ be a primitive character modulo $m'$, regarded as a character of
$\U_N$, and let $g\colon\U_N\to\C$ factor through $\U_{m''}$. If
$\sum_{v\in\U_N}g(v)\bar\xi(v)\ne0$, then $m'\mid m''$.
\end{lem}

\begin{proof}
Let $H=\ker(\U_N\to\U_{m''})$. The sum is $\sum_{v_0}g(v_0)\bar\xi(v_0)\sum_{h\in H}\bar\xi(h)$ over coset
representatives $v_0$, so $\xi$ is trivial on $H$. Then $\xi$ is trivial on the subgroup generated
by $H$ and $\ker(\U_N\to\U_{m'})$, which is $\ker(\U_N\to\U_{\gcd(m',m'')})$ (check one prime at a time:
locally the two kernels are $\{x\equiv1\bmod\ell^{a'}\}$ and $\{x\equiv1\bmod\ell^{a''}\}$, one containing
the other). So $\xi$ is induced from a character modulo $\gcd(m',m'')$, and primitivity gives
$m'\mid m''$.
\end{proof}

\subsection{Periods of the weights}
\begin{lem}\label{lem:diffunits}
Let $D_0\mid D$. The subgroup of $\Z/D\Z$ generated by the differences $u-u'$ of units
$u,u'\in\U_D$ with $u\equiv u'\equiv1\pmod{D_0}$ contains $D_0\Z/D\Z$ if $D$ is odd, and $2D_0\Z/D\Z$ if
$D$ is even. In particular, for $D_0=1$, the differences of units generate $\Z/D\Z$ if $D$ is
odd and $2\Z/D\Z$ if $D$ is even.
\end{lem}

\begin{proof}
By the Chinese remainder theorem it suffices to produce, for each prime $\ell\mid D$, a difference $u-u'$
which is divisible by the full power of every other prime of $D$ and whose $\ell$-adic valuation is at most
$v_\ell(D_0)$ if $\ell$ is odd and at most $v_\ell(D_0)+1$ if $\ell=2$. Take $u'=1$ and $u\equiv1$ modulo
the other prime powers of $D$, and modulo $\ell^{v_\ell(D)}$ take $u\equiv1+\ell^{v_\ell(D_0)}$ if this
is a unit (that is, unless $\ell=2$ and $v_2(D_0)=0$), and $u\equiv3$ otherwise.
\end{proof}

\begin{lem}[No common period]\label{lem:noperiod}
Let $D\mid p^\Lambda-1$, and let $Y\subset(p^\Lambda-1)^{-1}\Z/\Z$ be a nonempty set with $\ell Y=Y$ for
every prime $\ell\mid D$. Suppose $\tau\in\Z/D\Z$ satisfies
$F_\Lambda((X+\tau)/D+y)=F_\Lambda(X/D+y)$ for all $X\in\Z/D\Z$ and $y\in Y$. If $\tau\ne0$, then
$F_\Lambda(X/D+y)=\Lambda/2$ for all $X$ and $y$.
\end{lem}

\begin{proof}
The common periods form a subgroup of $\Z/D\Z$. If it is nonzero it contains an element of prime order
$\ell$, hence $D/\ell$. Then all $\ell$ terms on the left of \eqref{dist}, for $T=X/D+y$, equal
$F_\Lambda(T)$, so $G(X,y)=F_\Lambda(X/D+y)-\Lambda/2$
satisfies $\ell\,G(X,y)=G(\ell X,\ell y)$. As $\ell y\in Y$, iteration gives
$\ell^iG(X,y)=G(\ell^iX,\ell^iy)$ for all $i\ge0$. Since $0\le F_\Lambda\le\Lambda$, $G$ is bounded, so $G=0$.
\end{proof}

\begin{lem}[Half-shift]\label{lem:halfshift}
Let $D$ be even with $D\mid p^\Lambda-1$, and let $y_A,y_B\in(p^\Lambda-1)^{-1}\Z/\Z$. If
$F_\Lambda(X/D+y_A)=F_\Lambda((X+D/2)/D+y_B)$ for all $X\in\Z/D\Z$, then
\[
 F_\Lambda\Bigl(\frac X{D/2}+2y_A\Bigr)=F_\Lambda\Bigl(\frac X{D/2}+2y_B\Bigr)\qquad(X\in\Z/(D/2)\Z).
\]
\end{lem}

\begin{proof}
The hypothesis at $X+D/2$ reads $F_\Lambda(X/D+1/2+y_A)=F_\Lambda(X/D+y_B)$. Adding it to the hypothesis at
$X$ and applying \eqref{dist} with $\ell=2$ to $T=X/D+y_A$ and to $T=X/D+y_B$ gives
$F_\Lambda(2X/D+2y_A)=F_\Lambda(2X/D+2y_B)$, and $2X/D=X/(D/2)$ with $X$ modulo $D/2$.
\end{proof}

\subsection{Auxiliary characters}
\begin{lem}\label{lem:aux}
Recall that $q=p^f$ and $d=q-1$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The order of $p$ modulo $d$ is $f$. If $q\notin\{2,3,4\}$, then $-1\notin\langle p\rangle\subset\U_d$.
\item If $p$ is odd and $f$ is even, the order of $p$ modulo $d/2$ is $f$, and $-1\notin\langle p\rangle\subset\U_{d/2}$
unless $q=9$.
\item Assume $q\notin\{2,3,4\}$, and let $D_1$ be an integer prime to $p$ which is a multiple of $d$ or, in
the situation of \textup{(ii)} with $q\ne9$, of $d/2$. Let $o$ be the order of
$p$ in $\U_{D_1}$. For every $o$-th root of unity $\zeta$ and every sign $\epsilon$ there is a character
$\eta$ of $\U_{D_1}$ with $\eta(p)=\zeta$ and $\eta(-1)=\epsilon$, and the set of such $\eta$ is a coset of
the group of characters trivial on $\langle p,-1\rangle$.
\end{enumerate}
\end{lem}

\begin{proof}
(i) For $0<i<f$, $0<p^i-1<d$, so $p^i\not\equiv1\pmod d$. If $p^i\equiv-1\pmod d$ with $0\le i<f$, then
$d\le p^i+1\le p^{f-1}+1$, i.e.\ $p^{f-1}(p-1)\le2$, which happens only for $q\in\{2,3,4\}$.
(ii) Put $X=p^{f/2}\ge3$, so $d/2=(X^2-1)/2$. An order smaller than $f$ is at most $f/2$, and
$p^{f/2}-1<(X^2-1)/2$; so the order is $f$. If $p^i\equiv-1\pmod{d/2}$ with $0\le i<f$, then $p^{2i}\equiv1$,
so $f\mid2i$; here $i\ne0$, because $d/2=(X^2-1)/2\ge4>2$. Hence $i=f/2$, and $(X^2-1)/2$ divides
$X+1$, i.e.\ $X-1\mid2$, so $X=3$ and $q=9$. Conversely, for $q=9$ one has $3\equiv-1\pmod4$.
(iii) By (i), (ii), and projection to $\U_d$ (respectively $\U_{d/2}$), $-1\notin\langle p\rangle$ in
$\U_{D_1}$, so $\langle p,-1\rangle=\langle p\rangle\times\langle-1\rangle$ and the prescribed values
define a character of this subgroup. Characters of subgroups of finite abelian groups extend, and two
extensions differ by a character trivial on the subgroup.
\end{proof}

\section{Generation with prime-power orbit lengths}\label{sec:gen}

We prove the generation lemma (Lemma~\ref{gen}), which is used to recover the norm coordinate.

\begin{lem}\label{lem:PeS}
Put $S=R$ if $r\nmid d$, and $S=R/r^k$ if $r\mid d$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $r\mid d$, write $d=r^\kappa e$ with $r\nmid e$. Then $v_r(R)=k$, the integers $P=r^{\kappa+k}$, $e$,
and $S$ are pairwise coprime, and $M=ePS$.
\item In both cases $S$ is odd and prime to $rd$, and $M=dS$ if $r\nmid d$.
\item For every prime power $\ell^v$ exactly dividing $S$, the order $\ord_{\ell^v}(q)$ of $q$ modulo $\ell^v$
equals $\ord_\ell(q)$; it is $r^{b_\ell}$ with $1\le b_\ell\le k$, and $\ell\equiv1\pmod{2r^{b_\ell}}$.
In particular $\ell\ge2r^{b_\ell}+1$.
\end{enumerate}
\end{lem}

\begin{proof}
Since $q\equiv1\pmod d$, $R=1+q+\dots+q^{n-1}\equiv n\pmod d$, so $\gcd(R,d)=\gcd(n,d)$ is a power of $r$.
If $r\nmid d$, this gcd is $1$; moreover $q^n=q^{r^k}\equiv q\not\equiv1\pmod r$, so $r\nmid M$ and
$\gcd(R,rd)=1$. If $r\mid d$, the lifting-the-exponent lemma for the odd prime $r$ gives
$v_r(q^n-1)=v_r(q-1)+v_r(n)$, so $v_r(R)=k$; then $S=R/r^k$ is prime to $r$ and to $e$, and
$M=dR=e\cdot r^\kappa\cdot r^kS=ePS$. If $q$ is even, $M$ is odd; if $q$ is odd, $R\equiv n\pmod2$ is odd. This
proves (i) and (ii). For (iii), $\ord_{\ell^v}(q)$ divides $n$, and it is not $1$ as $\ell\nmid d$. It is
$\ord_\ell(q)$ times a power of $\ell$, and a power of $r\ne\ell$; so $\ord_{\ell^v}(q)=\ord_\ell(q)=r^{b_\ell}$
with $1\le b_\ell\le k$. Hence $r^{b_\ell}\mid\ell-1$, and $\ell\equiv1\pmod{2r^{b_\ell}}$ as $r$ and $\ell$ are
odd.
\end{proof}

Let $m>1$ be a divisor of $S$, with prime-power factorization $m=\prod_{i\in\Omega}\ell_i^{v_i}$, where
$\Omega$ is a finite index set, the $\ell_i$ are distinct primes, and $v_i\ge1$. Put
$o_i=\ord_{\ell_i^{v_i}}(q)$, which is $r^{b_{\ell_i}}$ in the notation of Lemma~\ref{lem:PeS}(iii), $H_i=\varphi(\ell_i^{v_i})$, and
$r^b=\max_io_i=\ord_m(q)$. For
$0\le s\le b$ let
\[
 X_s(m)=\{\xi\text{ primitive modulo }m:\ \xi(q)\text{ has exact order }r^s\},
\]
and for a nonempty subset $I\subseteq\Omega$ let $X_s^I(m)$ be the set of $\xi\in X_s(m)$ whose local
components satisfy $\prod_{i\in I}\xi_i(-1)=-1$ (odd parity on $I$). Thus $X_0(m)$ is the set of primitive
characters modulo $m$ trivial on $q$, and, as $\xi(-1)=\prod_{i\in\Omega}\xi_i(-1)$, $X_0^\Omega(m)$ is the set
of odd ones.

\begin{lem}[Generation]\label{gen}
Let $m>1$ divide $S$ and $0\le s\le b$. Each of the sets $X_s(m)$ and $X_s^I(m)$, for every nonempty
$I\subseteq\Omega$, is nonempty and generates the group $\langle q^{r^s}\rangle^\perp$ of characters of
$\U_m$ trivial on $q^{r^s}$. Consequently, if $\gamma\in\U_m$ satisfies $\xi(\gamma)=1$ for all $\xi$ in
one of these sets, then $\gamma\in\langle q^{r^s}\rangle$; if $s=b$, then $\gamma=1$.
\end{lem}

\begin{proof}
\emph{Step 1: coordinates.} For each $i$ the group $\U_{\ell_i^{v_i}}$ is cyclic of even order $H_i$, and $o_i\mid H_i$.
Choose a generator $\epsilon_i$ of its character group with $\epsilon_i(q)=e^{2\pi i/o_i}$ (for any generator
$\epsilon$, $\epsilon(q)=e^{2\pi iu/o_i}$ with $u$ prime to $o_i$; take $\epsilon^{u'}$ with $u'\in\U_{H_i}$,
$uu'\equiv1\pmod{o_i}$, which exists as $\U_{H_i}\to\U_{o_i}$ is onto). As $\epsilon_i$ is faithful and $-1$ has
order two, $\epsilon_i(-1)=-1$. Every
character of $\U_m$ is $\xi_a=\prod_i\epsilon_i^{a_i}$ for a unique exponent vector $a\in\prod_i\Z/H_i\Z$, and
\[
 \xi_a(q)=\exp\Bigl(2\pi i\sum_ia_i/o_i\Bigr),\qquad (\xi_a)_i(-1)=(-1)^{a_i}.
\]
The component $\epsilon_i^{a_i}$ is primitive if and only if $a_i\not\equiv0\pmod{H_i}$ and, when
$v_i\ge2$, $\ell_i\nmid a_i$ (the kernel of $\U_{\ell_i^{v_i}}\to\U_{\ell_i^{v_i-1}}$ is the subgroup of
order $\ell_i$). By Lemma~\ref{lem:PeS}(iii), $H_i\ge\ell_i-1\ge2o_i$ and $\ell_i>2o_i$, so \emph{every integer
$1\le a_i<2o_i$ is a primitive exponent}. The target group is
$Y_s=\{a:\sum_ia_i/o_i\in r^{-s}\Z/\Z\}$.

\emph{Step 2: a single prime factor and $s=0$.} If $|\Omega|=1$ and $s=0$, then $X_s(m)$ consists of the
primitive $\epsilon_1^{a}$ with $o_1\mid a$, and $Y_0=o_1\Z/H_1\Z$. The exponent $a=o_1$ is primitive and
odd, so it lies in $X_0(m)$ and in $X_0^{\Omega}(m)$, and it generates $Y_0$. From now on assume
$|\Omega|\ge2$ or $s\ge1$.

\emph{Step 3: residues modulo $o_i$.} Let $A=\prod_i\Z/o_i\Z$ and $\Theta\colon A\to\Q/\Z$,
$\Theta(z)=\sum_iz_i/o_i$, with image $r^{-b}\Z/\Z$ and kernel $V$. Let $V_s=\Theta^{-1}(r^{-s}\Z/\Z)$, let
$E_s$ be the set of $z\in A$ with $\Theta(z)$ of exact order $r^s$, and let $E_s^I$ be the set of
$z\in E_s$ with $z_i\ne0$ for some $i\in I$. We claim: \emph{$E_s^I$ is nonempty and generates $V_s$, and
for any two coordinates $i,i'$ there is $z\in E_s$ with $z_i\ne0$ and $z_{i'}\ne0$}. If $|\Omega|=1$ (so
$s\ge1$), $E_s$ is the set of elements of exact order $r^s$ of $\Z/r^b\Z$; these are nonzero and generate
$V_s$. Let $|\Omega|\ge2$. For $i\ne j$ put $g=\gcd(o_i,o_j)\ge r$; the vector with entries $o_i/g$ at $i$,
$-o_j/g$ at $j$, and $0$ elsewhere lies in $V$, so the projection of $V$ to the $i$-th coordinate has order
at least $r$. A fiber $\Theta^{-1}(x)$ is a coset of $V$, so the proportion of its elements with a
prescribed $i$-th coordinate is at most $1/r$. Let $x$ have exact order $r^s$. Given $v\in V$ and a
coordinate $i_0\in I$, at most a proportion $2/r<1$ of the $w\in\Theta^{-1}(x)$ have $w_{i_0}=0$ or
$(w+v)_{i_0}=0$; for any other $w$ both $w$ and $w+v$ lie in $E_s^I$, and $v=(w+v)-w$. Thus the subgroup
generated by $E_s^I$ contains $V$ and an element of $\Theta^{-1}(x)$, hence $V_s$; and $E_s^I\subseteq V_s$.
The same counting gives $z\in\Theta^{-1}(x)$ with two prescribed coordinates nonzero.

\emph{Step 4: primitive lifts.} Every $z\in A$ lifts to an exponent vector $a$ with primitive components and
$1\le a_i<2o_i$: if $z_i\ne0$ (representative $1\le z_i<o_i$) both $z_i$ and $z_i+o_i$ are allowed and they
have opposite parities; if $z_i=0$, take $a_i=o_i$, which is odd. Since $\xi_a(q)$ depends only on $z$, every
$z\in E_s$ lifts into $X_s(m)$, and every $z\in E_s^I$ lifts into $X_s^I(m)$ (fix the parity at a coordinate
of $I$ where $z$ is nonzero). In particular both sets are nonempty.

\emph{Step 5: residues modulo $2o_i$.} Let $B=\prod_i\Z/2o_i\Z$, $\rho\colon B\to A$ the reduction, and
$\delta_i\in B$ the element $o_i$ in coordinate $i$; the $\delta_i$ generate $\ker\rho$. Let $\Gamma\subseteq B$
be generated by the reductions of the exponent vectors of the set $X$ under consideration ($X_s(m)$ or
$X_s^I(m)$). By Steps~3 and~4, $\rho(\Gamma)=V_s$. Without parity condition, for each $i$ choose
$z\in E_s$ with $z_i\ne0$ and a lift $a$ with $a_i=z_i$; then $a$ and $a+o_ie_i$ both lie in $X_s(m)$, so
$\delta_i\in\Gamma$. With the parity condition on $I$: for $i\notin I$ choose $z\in E_s$ nonzero at $i$ and at
some $i'\in I$, lift it with odd parity on $I$, and change $a_i$ by $o_i$; this gives $\delta_i\in\Gamma$. For
$i\ne i'$ in $I$ choose $z$ nonzero at both, lift with odd parity on $I$ and change both $a_i,a_{i'}$ by
$o_i,o_{i'}$; this preserves the parity on $I$ and $\xi(q)$, and gives $\delta_i+\delta_{i'}\in\Gamma$. These
elements generate the subgroup $H_I\subset\ker\rho$ of elements with even parity on $I$, of index two.
Finally take $\gamma\in\Gamma$ the reduction of an element of $X_s^I(m)$, and let $o'$ be the (odd) order of
$\rho(\gamma)$ in the $r$-group $A$. Then $o'\gamma\in\ker\rho$ has odd parity on $I$, so $o'\gamma\notin H_I$ and
$\ker\rho\subseteq\Gamma$. In all cases $\Gamma=\rho^{-1}(V_s)$.

\emph{Step 6: the full dual.} The kernel of $\prod_i\Z/H_i\Z\to B$ is generated by the elements $2o_ie_i$.
Fix $i$. Choose $z\in E_s$ with $z_i\ne0$ and, under the parity condition, $z_{i'}\ne0$ for some $i'\in I$ (take
$i'=i$ if $i\in I$), and lift $z$ to $a$ as in Step~4, with odd parity on $I$ if required. Since
$\ell_i>2o_i$, $\ell_i\nmid2o_i$, so at most two residue classes of integers $h$ modulo $\ell_i$ satisfy
$\ell_i\mid a_i+2o_ih$ or $\ell_i\mid a_i+2o_i(h+1)$; as $\ell_i\ge3$, some $h$ lies in neither. Let $a'$ and
$a''$ be obtained from $a$ by replacing $a_i$ by $a_i+2o_ih$ and by $a_i+2o_i(h+1)$. Their $i$-th entries are
prime to $\ell_i$ and congruent to $z_i\ne0$ modulo $o_i$, hence nonzero modulo $H_i$, as $o_i\mid H_i$; so $a'$
and $a''$ have primitive components. As $2o_ih$ is even and divisible by $o_i$, they have the same parities
and the same value at $q$ as $a$, so they lie in $X$, and $2o_ie_i=a''-a'$ lies in the group generated by $X$.
Together with Step~5 this shows that $X$ generates the full preimage of $V_s$, which is $Y_s$.

The last assertion follows because a finite abelian group is the double annihilator of each of its
subgroups, and $\langle q^{r^b}\rangle=\{1\}$ in $\U_m$.
\end{proof}

\begin{lem}\label{lem:square}
Let $m>1$ divide $S$, with the notation of Lemma~\ref{gen}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $b\ge1$, there is $\xi\in X_b(m)$ with $\xi^2\in X_b(m)$.
\item If $|\Omega|\ge2$, or $\Omega=\{1\}$ and $H_1>2o_1$, there is $\xi\in X_0(m)$ with $\xi^2\in X_0(m)$.
\item If $\Omega=\{1\}$ and $H_1=2o_1$, then $m=\ell$ is prime, $\ell=2o_1+1$, and $X_0(m)$ consists of the
quadratic character modulo $\ell$ alone.
\end{enumerate}
\end{lem}

\begin{proof}
We use the coordinates of Step~1 of the proof of Lemma~\ref{gen}; exponents $1\le a_i<2o_i$ are primitive.
(i) Take $a_i=1$ for all $i$. Then $r^b\sum_i1/o_i\equiv\#\{i:o_i=r^b\}\pmod r$. If this is
$\not\equiv0\pmod r$, then $\xi_a(q)$ has exact order $r^b$; otherwise change one $a_i$ with $o_i=r^b$ to
$2$. The doubled exponents are $2$ or $4$, and $4<2o_i$; and $\xi^2(q)=\xi(q)^2$ has the same exact order
since $r$ is odd. (ii) If $|\Omega|\ge2$, choose residues $z_i\in\{1,\dots,r-1\}$ with
$\sum_iz_i\equiv0\pmod r$ (pairs $1,r-1$, and one triple $1,1,r-2$ if $|\Omega|$ is odd), and put
$a_i=z_io_i/r$. Then $\sum_ia_i/o_i\in\Z$, and $1\le a_i<2a_i<2o_i$, so $\xi_a$ and $\xi_a^2$ lie in
$X_0(m)$. If $\Omega=\{1\}$ and $H_1>2o_1$ (so $H_1\ge4o_1$, as $H_1/o_1$ is even), take $a=o_1$: $2a=2o_1$ is
nonzero modulo $H_1$ and prime to $\ell_1>2o_1$. (iii) $H_1=(\ell_1-1)\ell_1^{v_1-1}=2o_1\le\ell_1-1$ forces
$v_1=1$ and $\ell_1=2o_1+1$. The characters with $\xi(q)=1$ are $\epsilon_1^a$ with $o_1\mid a$, i.e.\
$a\in\{0,o_1\}$, and only $a=o_1$ (the quadratic character) is primitive.
\end{proof}

For $q=p$ and $n$ prime, where all local orders equal $n$, the case $s=0$ of Lemma~\ref{gen} and the exception in
Lemma~\ref{lem:square}(iii) are essentially contained in \cite[Theorem~3.5 and Lemma~3.6]{LiYuan2026}.

\section{Characters of base--norm type}\label{sec:basenorm}

We classify the valuation equivalent pairs of base--norm type (Proposition~\ref{prop:basenorm}).

\begin{defn}\label{def:basenorm}
A regular fraction $t$ is of \emph{base--norm type} if its denominator divides $dS$. Since $\gcd(d,S)=1$, such a $t$ is
uniquely
\[
 t=\frac{a_d}{d}+\frac{\alpha}{m}\qquad(a_d\in\Z/d\Z,\ m\mid S,\ \alpha\in\U_m),
\]
the \emph{base coordinate} $a_d$ and the \emph{norm coordinate} $\alpha/m$, of \emph{norm order} $m$.
Since $q\equiv1\pmod d$, the $q$-orbit of $t$ has $\ord_m(q)$ elements; so $\ord_m(q)=n$ and $m>1$.
\end{defn}

If $r\nmid d$, then $M=dS$ (Lemma~\ref{lem:PeS}) and every regular fraction is of base--norm type. If
$r\mid d$, a fraction $t=x/P+z/e+y/S$ is of base--norm type exactly when $r^k\mid x$.

For $q=4$ let $\cC$ denote the set of regular fractions whose denominator divides $2^n+1$; these are the regular
characters trivial on $\F_{2^n}^\times$, since $\F_{2^n}^\times$ is the subgroup of index $2^n+1$ of the
cyclic group $\F_{4^n}^\times$. For a divisor $m$ of $S$ and $q\in\{4,9\}$ we have $q^n\equiv1\pmod m$, so
$p^n\equiv\pm1$ modulo each prime-power factor $\ell_i^{v_i}$ of $m$ (a cyclic group has one element of
order two); put $I(m)=\{i\in\Omega:\ p^n\equiv1\pmod{\ell_i^{v_i}}\}$.

\begin{lem}\label{lem:constant}
Let $q=4$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $t\in\cC$, then $F(u(t+\nu/d))=nf/2$ for all $u\in\U_M$ and $\nu\in\Z/d\Z$.
\item A fraction $t$ of base--norm type with norm order $m$ lies in $\cC$ if and only if $I(m)=\varnothing$.
\end{enumerate}
\end{lem}

\begin{proof}
(i) Here $d=3$ divides $2^n+1$ since $n$ is odd, so $T=u(t+\nu/d)$ satisfies $(2^n+1)T=0$, and $T\ne0$
because twists of regular characters are regular. Apply Lemma~\ref{lem:weights}(ii) with $\Lambda=nf=2n$.
(ii) $(2^n+1)a_d/3\in\Z$ always, and $(2^n+1)\alpha/m\in\Z$ exactly when $2^n\equiv-1\pmod m$, i.e.\
$I(m)=\varnothing$.
\end{proof}

\begin{lem}\label{lem:crt}
Let $t_A=a_d/d+\alpha_A/m_A$ and $t_B=b_d/d+\alpha_B/m_B$ be of base--norm type, put $\delta=b_d-a_d$, and
\[
 \Phi_A(X,v)=F\Bigl(\frac{X}{d}+\frac{v\alpha_A}{m_A}\Bigr),\qquad
 \Phi_B(X,v)=F\Bigl(\frac{X}{d}+\frac{v\alpha_B}{m_B}\Bigr)\qquad(X\in\Z/d\Z,\ v\in\U_S).
\]
Then $t_A,t_B$ are valuation equivalent if and only if
\begin{equation}\label{crt}
 \Phi_A(X,v)=\Phi_B(X+u\delta,v)\qquad(X\in\Z/d\Z,\ u\in\U_d,\ v\in\U_S).
\end{equation}
\end{lem}

\begin{proof}
For $u\in\U_M$, $u(t_A+\nu/d)=u(a_d+\nu)/d+u\alpha_A/m_A$ depends only on the images $u_d\in\U_d$ and
$u_S\in\U_S$ of $u$, and $\U_M\to\U_d\times\U_S$ is surjective. Put $X=u_d(a_d+\nu)$; then
$u_d(b_d+\nu)=X+u_d\delta$, and for fixed $u_d$ the map $\nu\mapsto X$ is a bijection of $\Z/d\Z$.
\end{proof}

\begin{lem}\label{lem:bnpairs}
Let $m>1$ divide $S$, and let $\xi\in X_0(m)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $q\notin\{2,3,4\}$, there is a character $\eta$ of $\U_d$ such that $(\eta,\xi)$ is a detecting
pair modulo $(d,m)$. If moreover $p$ is odd, $f$ is even, and $q\ne9$, the same holds with $\U_{d/2}$.
\item If $q\in\{2,3\}$, then $\U_d$ is trivial, and $(1,\xi)$ is a detecting pair if and only if
$\xi(-1)=-1$, that is, $\xi\in X_0^\Omega(m)$.
\item Let $q\in\{4,9\}$, and put $D=3$ if $q=4$ and $D=4$ if $q=9$, so that $p\equiv-1\pmod D$. Then $\xi$ admits a character $\eta$ of $\U_D$ forming a detecting pair if and
only if $\xi\in X_0^{I(m)}(m)$; in particular $I(m)\ne\varnothing$.
\end{enumerate}
\end{lem}

\begin{proof}
(i) $\xi(p)^{-1}$ is an $f$-th root of unity, since $\xi(p)^f=\xi(q)=1$; apply Lemma~\ref{lem:aux}(iii)
with $D_1=d$ (respectively $d/2$), where $p$ has order $f$. (ii) If $q=p\in\{2,3\}$, then $\xi(p)=\xi(q)=1$.
(iii) Here $\U_D=\{\pm1\}$ and $p\equiv-1$, so a character $\eta$ of $\U_D$ has $\eta(p)=\eta(-1)$, and the
two conditions $\eta(p)=\xi(p)^{-1}$, $\eta(-1)=-\xi(-1)$ are compatible if and only if
$\xi(p)^{-1}=-\xi(-1)$. As $\xi(p)^2=\xi(q)=1$ and $n$ is odd,
$\xi(p)^{-1}=\xi(p)=\xi(p)^n=\xi(p^n)=\prod_{i\notin I(m)}\xi_i(-1)$, so the condition is
$\prod_{i\in I(m)}\xi_i(-1)=-1$.
\end{proof}

\begin{prop}\label{prop:basenorm}
Let $t_A=a_d/d+\alpha_A/m_A$ and $t_B=b_d/d+\alpha_B/m_B$ be regular fractions of base--norm type which
are valuation equivalent. Then one of the following holds:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $t_B=q^it_A$ for some $i$;
\item $q=4$ and $t_A,t_B\in\cC$;
\item $q=9$, $m_A=m_B=\ell$ is a prime with $\ell=2n+1$ and $3^n\equiv-1\pmod\ell$,
$b_d\equiv a_d+4\pmod8$, and $\Leg{\alpha_B/\alpha_A}{\ell}=-1$, where $\Leg{\cdot}{\ell}$ is the Legendre
symbol.
\end{enumerate}
\end{prop}

\begin{proof}
For a divisor $m>1$ of $S$ let $X(m)$ be $X_0(m)$ if $q\notin\{2,3,4\}$, $X_0^\Omega(m)$ if
$q\in\{2,3\}$, and $X_0^{I(m)}(m)$ if $q=4$ and $I(m)\ne\varnothing$. By Lemmas~\ref{gen}
and~\ref{lem:bnpairs}, in each of these cases $X(m)$ is nonempty, generates $\langle q\rangle^\perp$, and
every $\xi\in X(m)$ is the second member of a detecting pair modulo $(d,m)$. We regard $\Phi_A,\Phi_B$ as
functions on $\Z/d\Z\times\U_{m_A}$, respectively $\Z/d\Z\times\U_{m_B}$.

\emph{Step 1: the constant family.} Let $q=4$. If $t_A\in\cC$, then $\cV_{t_A}\equiv nf/2$
(Lemma~\ref{lem:constant}), hence $\cV_{t_B}\equiv nf/2$ and $\Phi_B$ is constant. If $t_B\notin\cC$, then
$I(m_B)\ne\varnothing$, $X(m_B)\neq\varnothing$, and $\Phi_B$ is not constant by
Corollary~\ref{cor:detect}(i), a contradiction. So $t_A\in\cC$ implies $t_B\in\cC$, and conversely; this is
case (ii). From now on, if $q=4$, then $t_A,t_B\notin\cC$, so $X(m_A)$ and $X(m_B)$ are defined.

\emph{Step 2: the norm orders agree.} Let $\xi\in X(m_A)$ and $(\eta,\xi)$ a detecting pair. By
Corollary~\ref{cor:detect}(ii) there is $X_0$ such that $v\mapsto\Phi_A(X_0,v)$ has a nonzero
$\xi$-coefficient on $\U_{m_A}$, hence also on $\U_S$ (summing over the fibers of $\U_S\to\U_{m_A}$
multiplies it by $\varphi(S)/\varphi(m_A)$). By \eqref{crt} with $u=1$ this function equals
$v\mapsto\Phi_B(X_0+\delta,v)$, which factors through $\U_{m_B}$. Lemma~\ref{lem:orth} gives $m_A\mid m_B$.
By symmetry $m_A=m_B=:m$.

\emph{Step 3: the shift.} Comparing \eqref{crt} for $u,u'\in\U_d$ and putting $Y=X+u\delta$, we get
$\Phi_B(Y,v)=\Phi_B(Y+(u'-u)\delta,v)$ for all $Y,v$. So every $(u'-u)\delta$ is a common period of the
functions $Y\mapsto F(Y/d+y)$, $y\in\{v\alpha_B/m:v\in\U_m\}$; this set is stable under multiplication by
every prime $\ell\mid d$, since $\gcd(d,m)=1$. The functions are not all equal to $nf/2$ by
Corollary~\ref{cor:detect}(i). By Lemmas~\ref{lem:diffunits} and~\ref{lem:noperiod}, $\delta=0$ if $d$ is odd,
and $\delta\in\{0,d/2\}$ if $d$ is even.

\emph{Step 4: $\delta=0$.} Then $\Phi_A=\Phi_B$, so their coefficients agree, and
Corollary~\ref{cor:detect}(iii) gives $\xi(\alpha_B/\alpha_A)=1$ for all $\xi\in X(m)$. By Lemma~\ref{gen},
$\alpha_B=q^i\alpha_A$ for some $i$, and since $q^ia_d\equiv a_d\pmod d$, $t_B=q^it_A$: case (i).

\emph{Step 5: $\delta=d/2$.} Now $d$ is even, so $p$ is odd and $q\ge3$. Write $t_A=a/M$, $t_B=b/M$. Then
$a=a_dR+\alpha_AM/m$ and $b=b_dR+\alpha_BM/m$, and $d\mid M/m$, so $b-a\equiv\tfrac d2R\pmod d$. Since $R$ is
odd (Lemma~\ref{lem:PeS}(ii)), $v_2(b-a)=v_2(d)-1$.

\emph{(5a) $f$ odd.} Then $(p^f-1)/(p-1)=1+p+\dots+p^{f-1}$ is odd, so $v_2(p-1)=v_2(d)>v_2(b-a)$,
contradicting $a\equiv b\pmod{p-1}$ (Lemma~\ref{lem:valdata}(iii)). This includes $q=3$.

\emph{(5b) $f$ even and $q\ne9$.} As $u\,d/2\equiv d/2\pmod d$ for $u\in\U_d$, \eqref{crt} reads
$\Phi_A(X,v)=\Phi_B(X+d/2,v)$. Lemma~\ref{lem:halfshift} with $\Lambda=nf$, $D=d$, $y_A=v\alpha_A/m$, and
$y_B=v\alpha_B/m$ gives
\begin{equation}\label{doubled}
 F\Bigl(\frac{X}{d/2}+\frac{v'\alpha_A}{m}\Bigr)=F\Bigl(\frac{X}{d/2}+\frac{v'\alpha_B}{m}\Bigr)
 \qquad(X\in\Z/(d/2)\Z,\ v'\in\U_m),
\end{equation}
where $v'=2v$ runs over $\U_m$ as $m$ is odd. Every $\xi\in X_0(m)$ is part of a detecting pair modulo
$(d/2,m)$ (Lemma~\ref{lem:bnpairs}(i)), so Corollary~\ref{cor:detect}(iii) applied to \eqref{doubled} gives
$\xi(\alpha_B/\alpha_A)=1$, and Lemma~\ref{gen} gives $\alpha_B=q^i\alpha_A$. Replacing $t_B$ by $q^{-i}t_B$,
which has the same base coordinate and is valuation equivalent to $t_A$ (Lemma~\ref{lem:valdata}(iv)), we get
$\Phi_B=\Phi_A$, and $d/2$ is a
period of the nonconstant function $\Phi_A$ in $X$, contradicting Lemma~\ref{lem:noperiod}.

\emph{(5c) $q=9$.} Here $d=8$, $p=3$, $\delta=4$, and \eqref{doubled} holds with $d/2=4$. If
$I(m)\ne\varnothing$, then every $\xi\in X_0^{I(m)}(m)$ is part of a detecting pair modulo $(4,m)$
(Lemma~\ref{lem:bnpairs}(iii)), and the argument of (5b), with Lemma~\ref{gen} under the parity condition,
gives a contradiction ($\Phi_A$ is not constant by Lemma~\ref{lem:bnpairs}(i) and
Corollary~\ref{cor:detect}(i)). Hence $I(m)=\varnothing$, i.e.\ $3^n\equiv-1$ modulo every factor of $m$.
Let $\xi\in X_0(m)$ and let $\eta$ be a character of $\U_8$ with $\eta(3)=\xi(3)^{-1}$ and
$\eta(-1)=-\xi(-1)$ (Lemma~\ref{lem:bnpairs}(i)). As in the proof of Lemma~\ref{lem:bnpairs}(iii), now with
$I(m)=\varnothing$, $\xi(3)=\xi(3^n)=\prod_i\xi_i(-1)=\xi(-1)$, so $\eta(5)=\eta(-1)\eta(3)=-\xi(-1)\xi(-1)^{-1}=-1$.
The characters of $\U_8$ of conductor dividing $4$ are trivial on $5\equiv1\pmod4$, so $\eta$ is primitive
modulo $8$, and its stratum is $\U_8$. For odd $X$ we have $X+4\equiv5X\pmod8$, so by \eqref{crt} and
Corollary~\ref{cor:detect}(iv),
\[
 c_{\Phi_A}(\eta,\xi)=\sum_{X\in\U_8}\sum_v\Phi_B(5X,v)\bar\eta(X)\bar\xi(v)=\eta(5)\,c_{\Phi_B}(\eta,\xi)
 =-c_{\Phi_B}(\eta,\xi).
\]
With Corollary~\ref{cor:detect}(iii) this gives
\begin{equation}\label{neg}
 \xi(\alpha_B/\alpha_A)=-1\qquad\text{for every }\xi\in X_0(m).
\end{equation}
If some $\xi\in X_0(m)$ has $\xi^2\in X_0(m)$, then \eqref{neg} for $\xi$ and $\xi^2$ is contradictory. By
Lemma~\ref{lem:square}, the only remaining possibility is that $m=\ell$ is prime, $\ell=2\ord_m(q)+1=2n+1$,
and $X_0(m)$ consists of the quadratic character, so that \eqref{neg} says
$\Leg{\alpha_B/\alpha_A}{\ell}=-1$; moreover $3^n\equiv-1\pmod\ell$ since $I(m)=\varnothing$. This is
case (iii).
\end{proof}

\section{The rigid half-shift over \texorpdfstring{$\F_9$}{F9}}\label{sec:rigid}

This section analyzes case (iii) of Proposition~\ref{prop:basenorm}: at the level of valuations it is a
genuine coincidence exactly when $k$ is even, and at the level of Gauss sums it never is.

\begin{lem}\label{lem:rigidprimes}
Let $n=r^k$ and suppose $\ell=2n+1$ is prime.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $3^n\equiv-1\pmod\ell$, then $r=3$.
\item If $r=3$, then $3^n\equiv-1\pmod\ell$, and $\ell\equiv3\pmod8$ if $k$ is even, $\ell\equiv7\pmod8$
if $k$ is odd. If moreover $\ord_\ell(9)=n$, then $3$ is a primitive root modulo $\ell$.
\end{enumerate}
\end{lem}

\begin{proof}
Since $n$ is odd, $\ell\equiv3\pmod4$, so $\Leg3\ell=-\Leg\ell3$ by quadratic reciprocity, and
$3^n=3^{(\ell-1)/2}\equiv\Leg3\ell$. (i) If $r\ne3$, then $n\equiv\pm1\pmod3$. If $n\equiv1$, then
$3\mid2n+1=\ell$, impossible as $\ell\ge11$. If $n\equiv2$, then $\ell\equiv2\pmod3$ and
$\Leg3\ell=-\Leg23=1$. (ii) If $r=3$, then $\ell\equiv1\pmod3$ and $\Leg3\ell=-1$. Also $3^k\equiv1$ or
$3\pmod8$ according as $k$ is even or odd. If $\ord_\ell(9)=n$, then $\ord_\ell(3)\in\{n,2n\}$, and
$3^n\equiv-1$ excludes $n$; so $\ord_\ell(3)=2n=\ell-1$.
\end{proof}

\begin{prop}\label{prop:rigidval}
Let $q=9$, $n=3^k$, and let $\ell=2n+1$ be a prime with $\ord_\ell(9)=n$. Let $x\in\Z/8\Z$ and
$\alpha_A,\alpha_B\in\U_\ell$ with $\Leg{\alpha_B/\alpha_A}{\ell}=-1$, and put
$t_A=x/8+\alpha_A/\ell$, $t_B=(x+4)/8+\alpha_B/\ell$. Then $t_A,t_B$ are regular and not relatively
conjugate, and they are valuation equivalent if and only if $k$ is even.
\end{prop}

\begin{proof}
Both fractions are of base--norm type with norm order $\ell$ and $\ord_\ell(9)=n$, hence regular; their base
coordinates differ, so they are not relatively conjugate. Put $W(X,y)=F(X/8+y/\ell)$ for $X\in\Z/8\Z$,
$y\in\U_\ell$, and $g=\alpha_B/\alpha_A$. Since $u\cdot4\equiv4\pmod8$ for odd $u$, Lemma~\ref{lem:crt}
shows that valuation equivalence is equivalent to
\begin{equation}\label{rigideq}
 W(X,y)=W(X+4,gy)\qquad(X\in\Z/8\Z,\ y\in\U_\ell).
\end{equation}
Let $\mathcal Q\subset\U_\ell$ be the squares and $\mathcal N$ the nonsquares. Here $nf=2n=\ell-1$, and
$3$ is a primitive root modulo $\ell$ (Lemma~\ref{lem:rigidprimes}), so as $h$ runs over $0,\dots,2n-1$ the
residues $3^hy$ with $h$ even run once through $y\mathcal Q$, and those with $h$ odd once through
$y\mathcal N$; moreover $3^hX\equiv X$ or $3X\pmod8$ according as $h$ is even or odd. Hence
\[
 W(X,y)=\sum_{z\in y\mathcal Q}\fr{\tfrac X8+\tfrac z\ell}+\sum_{z\in y\mathcal N}\fr{\tfrac{3X}8+\tfrac z\ell}.
\]
For $X\in\Z/8\Z$ put $A_X=\sum_{z\in\mathcal Q}\fr{X/8+z/\ell}$. As $\ell\equiv3\pmod4$, $\mathcal N=-\mathcal Q$,
and $\fr{X/8-z/\ell}=1-\fr{-X/8+z/\ell}$ because $X/8-z/\ell\notin\Z$; so
$\sum_{z\in\mathcal N}\fr{X/8+z/\ell}=n-A_{-X}$. Hence
\[
 W(X,y)=\begin{cases}A_X+n-A_{-3X},& y\in\mathcal Q,\\ n-A_{-X}+A_{3X},& y\in\mathcal N.\end{cases}
\]
Put $T(X)=A_X+A_{-X-4}$, so that $T(X)=T(-X-4)$. Since $g\in\mathcal N$, a short computation (using
$12\equiv4\pmod8$) gives, for $y\in\mathcal Q$ and $y\in\mathcal N$ respectively,
\[
 W(X,y)-W(X+4,gy)=T(X)-T(-3X),\qquad W(X,y)-W(X+4,gy)=T(3X)-T(X+4).
\]
If $X$ is even, then $-3X\equiv X$ and $3X\equiv-X\pmod8$, and $T(-X)=T(X+4)$; so both differences
vanish. If $X$ is odd, then $4X\equiv4\pmod8$, so $-3X\equiv X+4$ and $3X\equiv-X-4$; hence
$T(3X)=T(X)$, and both differences equal $T(X)-T(X+4)$. Since $T(3)=A_3+A_1=T(1)$ and
$T(7)=A_7+A_5=T(5)$, \eqref{rigideq} is equivalent to
\[
 \Delta:=A_1+A_3-A_5-A_7=0 .
\]
Let $\lambda$ be the quadratic character modulo $\ell$, and $\epsilon_u=1$ for $u\in\{1,3\}$,
$\epsilon_u=-1$ for $u\in\{5,7\}$. Writing the indicator of $\mathcal Q$ as $(1+\lambda)/2$ and using
$\sum_{z\bmod\ell}\fr{y+z/\ell}=\fr{\ell y}+(\ell-1)/2$,
\[
 2\Delta=\sum_{u\in\U_8}\epsilon_u\bigl(\fr{u\ell/8}-\fr{u/8}\bigr)+S,\qquad
 S=\sum_{u\in\U_8}\epsilon_u\sum_{z\in\U_\ell}\lambda(z)\fr{\tfrac u8+\tfrac z\ell} .
\]
The double sum $S$ vanishes: $\epsilon_{-u}=-\epsilon_u$ and $\lambda(-z)=-\lambda(z)$ (as $\ell\equiv3\pmod4$), and
$\fr{-u/8-z/\ell}=1-\fr{u/8+z/\ell}$ since $u$ is odd; so the substitution $(u,z)\mapsto(-u,-z)$ gives
$S=\sum_u\epsilon_u\sum_z\lambda(z)-S=-S$. For the first sum,
$\sum_u\epsilon_u\fr{u/8}=(1+3-5-7)/8=-1$, while $\sum_u\epsilon_u\fr{u\ell/8}$ equals $(3+1-7-5)/8=-1$ if
$\ell\equiv3\pmod8$ and $(7+5-3-1)/8=1$ if $\ell\equiv7\pmod8$. So $\Delta=0$ or $1$ according as
$\ell\equiv3$ or $7\pmod8$, and Lemma~\ref{lem:rigidprimes}(ii) finishes the proof.
\end{proof}

We need the following Gauss sums over $\F_9$. Let $\omega_1=\omega|_{\F_9^\times}$, the
Teichm\"uller character of $\F_9$, and $\rho_x=\omega_1^{-x}$ for $x\in\Z/8\Z$. Since $\N(y)=y^R$ and
$\omega(y)^R=\omega_1(\N y)$, the character of $\F_{9^n}^\times$ with fraction $x/8$ is $\rho_x\circ\N$.
Let $g(\rho)=G_{\psi_0}(\rho)$ be the canonical Gauss sum over $\F_9$.

\begin{lem}\label{lem:f9}
$g(\rho_0)=-1$, $g(\rho_4)=3$, and $g(\rho_5)/g(\rho_1)$ is $\varpi=(1+\sqrt{-2})^2/3=(-1+2\sqrt{-2})/3$ or
its complex conjugate.
\end{lem}

\begin{proof}
Write $\F_9=\F_3(i)$ with $i^2=-1$; then $\gamma=1+i$ has order $8$, and its powers
$\gamma^h$, $h=0,\dots,7$, are $1$, $1+i$, $2i$, $1+2i$, $2$, $2+2i$, $i$, $2+i$, with traces
$\Tr_{\F_9/\F_3}(u+vi)=2u$ equal to $2,2,0,2,1,1,0,1$. Let $\zeta_3=e^{2\pi i/3}$ and
$\zeta_8=e^{2\pi i/8}$, and for $s\in\Z/8\Z$ put $g_s=\sum_h\zeta_8^{sh}\zeta_3^{\Tr\gamma^h}$. For $s=4$ this
is $\zeta_3^2(1-1-1)+\zeta_3(1-1-1)+2=3$. For odd $s$, using $\zeta_8^{4s}=-1$,
\[
 g_s=(\zeta_3^2-\zeta_3)\bigl(1+\zeta_8^s+\zeta_8^{3s}\bigr),\qquad
 \zeta_8^s+\zeta_8^{3s}=\begin{cases}\sqrt{-2},&s\equiv1,3\pmod 8,\\-\sqrt{-2},&s\equiv5,7\pmod8,\end{cases}
\]
and $g_{5s}=(\zeta_3^2-\zeta_3)(1-\zeta_8^s-\zeta_8^{3s})$. Now $\rho_x(\gamma)=\zeta_8^{s_0x}$ for some odd
$s_0$, so $g(\rho_x)=g_{s_0x}$, $g(\rho_0)=-1$, $g(\rho_4)=3$, and
$g(\rho_5)/g(\rho_1)=(1\mp\sqrt{-2})/(1\pm\sqrt{-2})=(1\mp\sqrt{-2})^2/3$.
\end{proof}

Characters of order $8$ of $\F_9^\times$ are in the index-two case of \cite{YangXia2010}, as $\langle3\rangle$ has index
two in $\U_8$.

\begin{prop}\label{prop:rigidgauss}
Let $q=9$, $n$ odd, and $\ell=2n+1$ a prime with $3^n\equiv-1\pmod\ell$. Let $t_A=x/8+\alpha_A/\ell$ and
$t_B=(x+4)/8+\alpha_B/\ell$ be regular, with $\alpha_A,\alpha_B\in\U_\ell$. Then for every nontrivial
additive character $\psi$ of $\F_9$ there is a character $\sigma$ of $\F_9^\times$ with
$G_\psi(\chi_A\cdot(\sigma\circ\N))\ne G_\psi(\chi_B\cdot(\sigma\circ\N))$.
\end{prop}

\begin{proof}
Let $\psi=\psi_0(c\,\cdot)$ and suppose the twisted Gauss sums agree for all $\sigma$. Let $\mathfrak l$ be a prime
of $\Z[\zeta_{24\ell}]$ above $\ell$; all character values lie in this ring. Write
$\chi_A=(\rho_x\circ\N)\chi'_A$, where $\chi'_A$ (fraction $\alpha_A/\ell$) takes values in $\mu_\ell$;
since $\zeta_\ell\equiv1\pmod{\mathfrak l}$, $\chi_A(y)\equiv\rho_x(\N y)\pmod{\mathfrak l}$, and similarly
for $\chi_B$. The twist by $\rho_\nu\circ\N$ shifts $x$ by $\nu$. By the Hasse--Davenport relation
\cite{BEW1998}, $G_\psi(\rho\circ\N)=(-1)^{n-1}G_\psi(\rho)^n=G_\psi(\rho)^n$ for every character $\rho$ of
$\F_9^\times$ (on the left, a Gauss sum over $\F_{9^n}$). With
Lemma~\ref{lem:galois}(iii) we obtain, for every $y\in\Z/8\Z$,
\[
 \rho_y(c)^{-n}g(\rho_y)^n\equiv\rho_{y+4}(c)^{-n}g(\rho_{y+4})^n\pmod{\mathfrak l}.
\]
Since $\rho_{y+4}=\rho_y\rho_4$ and $\varepsilon=\rho_4(c)^{-n}=\rho_4(c)\in\{\pm1\}$, this says
$g(\rho_y)^n\equiv\varepsilon\,g(\rho_{y+4})^n$. At $y=0$, Lemma~\ref{lem:f9} gives $-1\equiv\varepsilon3^n\equiv-\varepsilon$,
so $\varepsilon=1$ ($\ell$ is odd). At $y=1$ we get $g(\rho_1)^n\equiv g(\rho_5)^n$; as $g(\rho_1)$ is prime to
$\mathfrak l$ (its norm is a power of $3$), $w^n\equiv1\pmod{\mathfrak l}$, where $w\in\{\varpi,\bar\varpi\}$.
We show that this is impossible. Note $w=(1\pm\sqrt{-2})^2/3$ for one choice of sign, and
$(1+\sqrt{-2})(1-\sqrt{-2})=3$ is prime to $\mathfrak l$. If $-2$ is a square modulo $\ell$, the image $s$ of
$\sqrt{-2}$ in the residue field lies in $\F_\ell$, and $w^n\equiv(1\pm s)^{\ell-1}/3^n\equiv1/(-1)=-1$. Otherwise the residue field of $\Q(\sqrt{-2})$ at $\ell$ is $\F_{\ell^2}$, and
its Frobenius acts as complex conjugation; so $w^\ell\equiv\bar w$, and $w\bar w=1$ gives
$w^{\ell+1}\equiv1$. Since $\gcd(n,\ell+1)=\gcd(n,2)=1$, $w^n\equiv1$ would force $w\equiv1\pmod{\mathfrak l}$.
But $3(w-1)=-4\pm2\sqrt{-2}$ has norm $24$, which is prime to $\ell$.
\end{proof}

\section{The shared prime: types and detection}\label{sec:shared}

We define types, prove the collapse identity, and compare the types of valuation equivalent fractions.
Throughout this section and the next, $r\mid d$, and $d=r^\kappa e$, $P=r^{\kappa+k}$, and $S$ are as in
\S\ref{ss:notation}. Then $q\notin\{2,3,9\}$ (as $r\nmid q-1$ for these $q$), and if $q=4$ then $r=3$,
$\kappa=1$, and $e=1$.

\subsection{Coordinates and types}
Write $t=x/P+z/e+y/S$ as in \S\ref{ss:notation}, and let $m$ be the additive order of $y/S$, so that
$y/S=\alpha/m$ with $\alpha\in\U_m$. By the Chinese remainder theorem $\U_M=\U_P\times\U_e\times\U_S$; we
write $u=(u_P,u_e,u_S)$. A twist $\nu/d$ decomposes as $\nu/d=\nu_1/r^\kappa+\nu_2/e=\nu_1r^k/P+\nu_2/e$,
where $(\nu_1,\nu_2)$ runs over $\Z/r^\kappa\Z\times\Z/e\Z$ as $\nu$ runs over $\Z/d\Z$. Hence
\begin{equation}\label{coords}
 u(t+\nu/d)=\frac{u_P(x+r^k\nu_1)}{P}+\frac{u_e(z+\nu_2)}{e}+\frac{u_S\alpha}{m}.
\end{equation}
Since $q\equiv1\pmod{r^\kappa e}$ and $v_r(q-1)=\kappa$, multiplication by $q$ fixes the $e$-coordinate, and
on $\U_P$ the element $q$ generates the cyclic group $\ker(\U_P\to\U_{r^\kappa})$ of order $r^k$.

\begin{defn}\label{def:layer}
The \emph{layer} of $t$ is $s=\max(0,k-v_r(x))\in\{0,\dots,k\}$, where $v_r(0)=\infty$. If $s\ge1$, then
$x=r^{k-s}x'$ with $x'\in\U_{P_s}$, where $P_s=r^{\kappa+s}$, and $x/P=x'/P_s$. Put
$P_0=r^\kappa$ and $J_s=\ker(\U_{P_s}\to\U_{r^\kappa})$, a cyclic group of order $r^s$ generated by $q$.
\end{defn}

By \eqref{coords}, the layer is unchanged by twists and by unit multiples, and the twists act on the
$P_s$-coordinate $x'$ by adding multiples of $r^s$. Multiplication by $q$ fixes the $e$-coordinate, moves
$x/P$ in an orbit of size $r^s$ (through $J_s$ acting on $x'$ if $s\ge1$; if $s=0$, then
$x/P\in r^{-\kappa}\Z/\Z$ is fixed), and moves $\alpha$ in an orbit of size $\ord_m(q)$. So the $q$-orbit of
$t$ has $\operatorname{lcm}(r^s,\ord_m(q))=\max(r^s,\ord_m(q))$ elements, both numbers being powers of $r$
dividing $n$, and $t$ is regular exactly when $s=k$ or $\ord_m(q)=n$.

\begin{defn}\label{def:types}
A regular fraction $t$ is \emph{ordinary of layer $s$} if $\ord_m(q)=n$; it has \emph{descent depth $j$}, where $1\le j\le k$, if $s=k$ and $\ord_m(q)=r^{k-j}$. For an ordinary $t$ put $\bar s=s$ and $j=0$; for $t$ of
depth $j$ put $\bar s=k-j$. In both cases put $\Lambda=r^{k-j}f$ and $T=r^jt$.
\end{defn}

Every regular fraction has exactly one type, and unit multiples and twists of $t$ have the same type and
the same $m$ as $t$. Ordinary fractions of layer $0$ are precisely the regular fractions of base--norm type.
Since $\gcd(m,d)=1$, $\ord_m(q)=1$ forces $m=1$; so depth $k$ means $m=1$, and depth $j<k$ means $m>1$.

\begin{lem}[Collapse]\label{lem:collapse}
Let $t$ have depth $j$, and put $Q_j=q^{r^{k-j}}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The orbit of $t$ under multiplication by $Q_j$ is $t+r^{-j}\Z/\Z$.
\item $T=r^jt$ lies in $(p^\Lambda-1)^{-1}\Z/\Z$, and $F(t)=\Lambda(r^j-1)/2+F_\Lambda(T)$.
\end{enumerate}
The same holds for every twist and every unit multiple of $t$.
\end{lem}

\begin{proof}
(i) $Q_j$ fixes the $e$-coordinate and, since $\ord_m(q)=r^{k-j}$, the norm coordinate. On $\U_P$, $Q_j$
generates the subgroup $\ker(\U_P\to\U_{r^{\kappa+k-j}})=\{1+r^{\kappa+k-j}w:w\in\Z/r^j\Z\}$, because $q$
generates $\ker(\U_P\to\U_{r^\kappa})$. Hence $Q_j^ht-t=(Q_j^h-1)x/P$ runs through the elements $wx/r^j$,
$w\in\Z/r^j\Z$, which are all of $r^{-j}\Z/\Z$ because $x$ is a unit.
(ii) $p^\Lambda-1=Q_j-1$ is divisible by $r^{\kappa+k-j}$ (lifting the exponent), by $e$, and by $m$, and these
are the denominators of the coordinates of $T$. By (i) and Lemma~\ref{lem:weights}(i),
$r^jF(t)=\sum_{i\bmod r^j}F(t+i/r^j)$, which equals $nf(r^j-1)/2+F(T)$ by \eqref{dist}. Finally
$F(T)=F_{r^j\Lambda}(T)=r^jF_\Lambda(T)$ by Lemma~\ref{lem:weights}(iv).
\end{proof}

For a regular $t$ of any type, Lemma~\ref{lem:collapse} (with $j=0$ for ordinary $t$, where it is trivial)
gives
\begin{equation}\label{centered}
 \cV_t(u,\nu)-\frac{nf}2=F_\Lambda\bigl(r^ju(t+\nu/d)\bigr)-\frac\Lambda2 .
\end{equation}

\subsection{Detecting characters}
For $q=4$ we use $\cC$ and the sets $I(m)$ of \S\ref{sec:basenorm}, now for all types.

\begin{lem}\label{lem:Cshared}
Let $q=4$ and let $t$ be regular with norm order $m$. Then $t\in\cC$ if and only if $m=1$ or
$I(m)=\varnothing$. In particular fractions of depth $k$ lie in $\cC$.
\end{lem}

\begin{proof}
By lifting the exponent, $v_3(2^n+1)=v_3(3)+v_3(n)=1+k$, so $(2^n+1)x/P=0$, and $(2^n+1)z/e=0$ as $e=1$. So
$(2^n+1)t=0$ if and only if $(2^n+1)\alpha/m=0$, that is, $m=1$ or $2^n\equiv-1\pmod m$.
\end{proof}

\begin{defn}\label{def:Xt}
Let $t$ be regular with norm order $m>1$, and not in $\cC$ if $q=4$. Its set of \emph{detecting norm
characters} is $X(t)=X_{\bar s}(m)$ if $q\ne4$, and $X(t)=X_{\bar s}^{I(m)}(m)$ if $q=4$, with $\bar s$ as in
Definition~\ref{def:types}. Note that $\ord_m(q)=r^{\bar s}$ if $t$ has positive depth, and
$\ord_m(q)=n\ge r^{\bar s}$ if $t$ is ordinary, so $X(t)$ is defined, nonempty, and generates
$\langle q^{r^{\bar s}}\rangle^\perp$ by Lemma~\ref{gen}.
\end{defn}

\begin{lem}\label{lem:sharedaux}
Let $t$ be as in Definition~\ref{def:Xt}, $\xi\in X(t)$, and $D_1=P_{\bar s} e$; if $p$ is odd and $f$ is even,
$D_1=P_{\bar s} e/2$ is also allowed. Then there is a character $\eta$ of $\U_{D_1}$ with
\[
 \eta(p)\xi(p)=1,\qquad\eta(-1)\xi(-1)=-1 ,
\]
and the set of such $\eta$ is a coset of the group of characters of $\U_{D_1}$ trivial on $\langle p,-1\rangle$.
If $\bar s\ge1$, the component $\eta_P$ of every such $\eta$ on $\U_{P_{\bar s}}$ is primitive.
\end{lem}

\begin{proof}
Suppose $q\ne4$, so $q\notin\{2,3,4,9\}$. The modulus $D_1$ is a multiple of $d$ (respectively $d/2$), so
the order of $p$ modulo $D_1$ is a multiple of $f$ by Lemma~\ref{lem:aux}; and $p^{fh}=q^h\equiv1$
modulo $D_1$ if and only if $r^{\bar s}\mid h$, since $q$ generates $J_{\bar s}$ and is $1$ modulo $e$. So $p$ has
order $r^{\bar s} f$ modulo $D_1$, and $\xi(p)^{r^{\bar s} f}=\xi(q)^{r^{\bar s}}=1$. Lemma~\ref{lem:aux}(iii) gives the
existence and the coset statement.

Let $q=4$; then $D_1=P_{\bar s}=3^{1+\bar s}$, and $2$ generates the cyclic group $\U_{3^{1+\bar s}}$ (it is a
primitive root modulo $9$), with $-1=2^{3^{\bar s}}$. So $\eta$ is determined by $\eta(2)=\xi(2)^{-1}$, which is
possible since $\xi(2)^{2\cdot3^{\bar s}}=\xi(q)^{3^{\bar s}}=1$, and the second condition becomes
$\xi(2)^{-3^{\bar s}}=-\xi(-1)$. Now $\epsilon=\xi(2)^{3^{\bar s}}$ is a sign and $3^{k-\bar s}$ is odd, so
$\epsilon=\xi(2^n)=\prod_{i\notin I(m)}\xi_i(-1)$, as $2^n\equiv\pm1$ modulo each factor of $m$. So the condition
is $\prod_{i\in I(m)}\xi_i(-1)=-1$, which holds by definition of $X(t)$. As $\langle2,-1\rangle=\U_{D_1}$, the
coset statement is trivial.

Finally let $\bar s\ge1$. Since $\xi(q)$ has exact order $r^{\bar s}$ and $\eta_e(q)=1$, $\eta_P(q)$ has exact
order $r^{\bar s}$. If $\eta_P$ were induced from $\U_{P_{\bar s}/r}$, then, as $q^{r^{\bar s-1}}\equiv1\pmod{P_{\bar s}/r}$,
we would have $\eta_P(q)^{r^{\bar s-1}}=1$.
\end{proof}

We now define the reduced weight of a regular $t$ with norm order $m>1$, that is, of an ordinary $t$ or a $t$
of depth $j<k$; depth $k$, where $m=1$, is treated without it (Proposition~\ref{prop:depthK}). Here $\bar s=0$
only for ordinary $t$ of layer $0$. If $\bar s\ge1$, the $P$-coordinate of $T=r^jt$ is $x_T/P_{\bar s}$ with
$x_T\in\U_{P_{\bar s}}$: $x_T=x'$ for ordinary $t$, and $x_T\equiv x\pmod{P_{\bar s}}$ for $t$ of depth $j$. Write
$T=x_T/P_{\bar s}+z_T/e+\alpha_T/m$, so $z_T=r^jz$ and $\alpha_T=r^j\alpha$. By \eqref{coords},
\begin{equation}\label{redcoords}
 r^ju(t+\nu/d)=\frac{u_P(x_T+\iota\nu_1)}{P_{\bar s}}+\frac{u_e(z_T+r^j\nu_2)}{e}+\frac{u_S\alpha_T}{m},
\end{equation}
where $\iota=r^s$ for ordinary $t$ of layer $s\ge1$ and $\iota=r^k$ for $t$ of depth $j$. For $\bar s=0$
we put $x_T=x/r^k\in\Z/P_0\Z$ and $\iota=1$; then \eqref{redcoords} holds as well, since $x/P=x_T/r^\kappa$,
and the $P$- and $e$-coordinates combine to the base coordinate $a_d/d$ of \S\ref{sec:basenorm}. The
\emph{reduced weight} of $t$ is
\[
 \Phi_t(X,Z,v)=F_\Lambda\Bigl(\frac X{P_{\bar s}}+\frac Ze+\frac{v\alpha_T}m\Bigr),
\]
where $Z\in\Z/e\Z$, $v\in\U_m$, and $X\in\U_{P_{\bar s}}$ if $\bar s\ge1$, $X\in\Z/P_0\Z$ if $\bar s=0$.
By \eqref{centered} and \eqref{redcoords}, $\cV_t(u,\nu)-nf/2=\Phi_t(X,Z,u_S)-\Lambda/2$ with
$X=u_P(x_T+\iota\nu_1)$ and $Z=u_e(z_T+r^j\nu_2)$, and every $(X,Z,v)$ arises in this way (take
$\nu_1=0$, $u_P=Xx_T^{-1}$, $u_e=1$, and $r^j\nu_2=Z-z_T$ if $\bar s\ge1$; if $\bar s=0$ take $u_P=1$ and
$\nu_1=X-x_T$).

\begin{prop}[Detection]\label{prop:detect}
Let $t$ be as in Definition~\ref{def:Xt}, $\xi\in X(t)$, and $\eta=\eta_P\eta_e$ as in
Lemma~\ref{lem:sharedaux} with $D_1=P_{\bar s} e$. Let $\cond_P$ and $\cond_e$ be the conductors of $\eta_P$
and $\eta_e$, and $\eta_P^{*}$ and $\eta_e^{*}$ the primitive characters inducing them; if $\bar s\ge1$,
then $\cond_P=P_{\bar s}$ and $\eta_P^{*}=\eta_P$ by Lemma~\ref{lem:sharedaux}. Then
\[
 c_t(\eta,\xi)=\sum_{w_P\in\U_{\cond_P}}\sum_{w_e\in\U_{\cond_e}}\sum_{v\in\U_m}
 \Phi_t\Bigl(\frac{P_{\bar s}}{\cond_P}w_P,\frac e{\cond_e}w_e,v\Bigr)
 \overline{\eta_P^{*}}(w_P)\overline{\eta_e^{*}}(w_e)\bar\xi(v)
\]
is nonzero, and $c_{t'}(\eta,\xi)=\xi(\alpha_{T'}/\alpha_T)\,c_t(\eta,\xi)$ if
$t'$ has the same type, layer, and norm order as $t$ \textup{(}so that $\Phi_{t'}$ differs from $\Phi_t$ only
through $\alpha_{T'}$\textup{)}. In particular $\Phi_t$ and $\cV_t$ are not constant. The same statements hold
with $e/2$ in place of $e$ and $D_1=P_{\bar s} e/2$, when $p$ is odd and $f$ is even.
\end{prop}

\begin{proof}
This is Lemma~\ref{lem:joint} with $\Lambda$ as in Definition~\ref{def:types}, the pairwise coprime moduli
$\cond_P$, $\cond_e$, and $m$, which divide $p^\Lambda-1$ by Lemma~\ref{lem:collapse}(ii), the primitive
characters $\eta_P^{*}$, $\eta_e^{*}$, and $\xi$, and $\beta=(1,1,\alpha_T)$, using
$((P_{\bar s}/\cond_P)w_P)/P_{\bar s}=w_P/\cond_P$ and likewise for $e$; the product character is odd and $1$ at $p$ by the choice of $\eta$.
The dependence on $\alpha_T$ is the factor $\xi(\alpha_T)$ in \eqref{joint}. If $\Phi_t$ were constant, $c_t$
would be a multiple of $\sum_v\bar\xi(v)=0$; and $\cV_t$ realizes all values of $\Phi_t$.
\end{proof}

\subsection{Comparison of types}
\begin{lem}\label{depthcomparison}
Let $r\mid d$ and let $t_A,t_B$ be regular and valuation equivalent, with norm orders $m_A,m_B$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $q=4$, then $t_A\in\cC$ if and only if $t_B\in\cC$.
\item If $t_A,t_B\notin\cC$ when $q=4$, then $m_A=m_B$; hence $t_A,t_B$ are both ordinary or have the same
descent depth.
\item If moreover both are ordinary, they have the same layer.
\end{enumerate}
\end{lem}

\begin{proof}
(i) If $t_A\in\cC$, then $\cV_{t_A}$, hence $\cV_{t_B}$, is constant (Lemma~\ref{lem:constant}(i)). If
$t_B\notin\cC$, then $m_B>1$ (Lemma~\ref{lem:Cshared}) and $\cV_{t_B}$ is not constant
(Proposition~\ref{prop:detect}). So $t_B\in\cC$, and conversely.

(ii) Suppose $m_A>1$, and let $\xi\in X(t_A)$ with $\eta$ as in Proposition~\ref{prop:detect}. As
$c_{t_A}(\eta,\xi)\ne0$, there are $X_0,Z_0$ such that $v\mapsto\Phi_{t_A}(X_0,Z_0,v)$ has a nonzero
$\xi$-coefficient on $\U_{m_A}$. For $u_P,u_e,\nu$ realizing $(X_0,Z_0)$ for $t_A$, consider the function
$u_S\mapsto\cV_{t_A}((u_P,u_e,u_S),\nu)=\cV_{t_B}((u_P,u_e,u_S),\nu)$ on $\U_S$. It is
$\Phi_{t_A}(X_0,Z_0,\cdot)+nf/2-\Lambda/2$ pulled back from $\U_{m_A}$, so it has a nonzero $\xi$-coefficient on
$\U_S$, and it factors through $\U_{m_B}$ by \eqref{coords}. As in Step~2 of the proof of
Proposition~\ref{prop:basenorm}, Lemma~\ref{lem:orth} gives $m_A\mid m_B$. So $m_A>1$ implies $1<m_A\mid m_B$, and symmetrically; hence $m_A=m_B$. The type is determined
by $\ord_m(q)$, which is $n$, respectively $r^{k-j}$.

(iii) Let $s_A,s_B$ be the layers, suppose $s_A\ge1$, and take $\xi,\eta$ as in (ii). As
$c_{t_A}(\eta,\xi)\ne0$, and here $\cond_P=P_{s_A}$ and $\eta_P^{*}=\eta_P$, there are $Z_0,v_0$ such that
$X\mapsto\Phi_{t_A}(X,Z_0,v_0)$ on $\U_{P_{s_A}}$ has a nonzero coefficient at $\eta_P$. With $\nu_1=0$ and $u_e,\nu_2,u_S$ realizing
$Z_0,v_0$, the function $u_P\mapsto\cV_{t_A}(u,\nu)=\Phi_{t_A}(u_Px'_A,Z_0,v_0)$ has a nonzero coefficient at
the character $\eta_P$ of $\U_P$, of conductor $P_{s_A}$; it equals $u_P\mapsto\cV_{t_B}(u,\nu)$, which factors
through $\U_{P_{s_B}}$ by \eqref{coords}. Lemma~\ref{lem:orth} gives $s_A\le s_B$, and by symmetry $s_A=s_B$
whenever one of them is positive.
\end{proof}

\section{Alignment and descent}\label{sec:descent}

We keep the notation of Section~\ref{sec:shared}. By Lemma~\ref{depthcomparison} it remains to treat
valuation equivalent regular fractions $t_A,t_B$ which are not in $\cC$ if $q=4$, have the same norm order $m$, and are either both
ordinary of the same layer $s$ (and $j=0$) or both of the same descent depth $j$; we assume this throughout
the section. For such fractions, by
\eqref{centered}, valuation equivalence is equivalent to
\begin{equation}\label{reduced}
 F_\Lambda\bigl(r^ju(t_A+\nu/d)\bigr)=F_\Lambda\bigl(r^ju(t_B+\nu/d)\bigr)\qquad(u\in\U_M,\ \nu\in\Z/d\Z),
\end{equation}
with $\Lambda=r^{k-j}f$: the reduced fractions $r^jt$ see only the twists by multiples of $r^j/d$.

\subsection{Positive reduced layer}
\begin{prop}\label{prop:intermediate}\label{prop:ordinary}
Let $r\mid d$, and let $t_A,t_B$ be valuation equivalent, with the same norm order $m$, not in $\cC$ if $q=4$,
and either both ordinary of the same layer $s\ge1$, in which case put $j=0$, or both of the same descent depth
$j$ with $1\le j<k$. Let $\bar s$ be as in Definition~\ref{def:types} and $\iota$ as in \eqref{redcoords}
\textup{(}so $\bar s=s$ and $\iota=r^s$ in the first case, and $\bar s=k-j$ and $\iota=r^k$ in the
second\textup{)}. Then for some $h\ge0$
\[
 r^jt_B=p^h\,r^jt_A,\qquad p^h\equiv1\pmod e,\qquad \iota\,(p^h-1)\equiv0\pmod{P_{\bar s}} .
\]
Consequently:
\begin{enumerate}[label=\textup{(\roman*)}]
\item in the first case, $f\mid h$ and $t_B=q^{h/f}t_A$;
\item in the second case, $d\mid r^j(p^h-1)$.
\end{enumerate}
\end{prop}

\begin{proof}
Here $\bar s\ge1$ and $m>1$ (as $\ord_m(q)$ is $n$, respectively $r^{k-j}$), so the reduced weights
$\Phi_A=\Phi_{t_A}$ and $\Phi_B=\Phi_{t_B}$ are defined on $\U_{P_{\bar s}}\times\Z/e\Z\times\U_m$, and
$X(t_A)=X(t_B)$. Write $r^jt_A=A/P_{\bar s}+a_e/e+\alpha'_A/m$ and $r^jt_B=B/P_{\bar s}+b_e/e+\alpha'_B/m$ as in
\eqref{redcoords}, with $A,B\in\U_{P_{\bar s}}$, and put $\delta_e=b_e-a_e$ and
$\gamma=\alpha'_B/\alpha'_A\in\U_m$. By \eqref{redcoords}, the twist parameter $\nu_1\in\Z/r^\kappa\Z$ adds
$\iota\nu_1$ to $A$ and to $B$ (well defined, as $P_{\bar s}\mid\iota r^\kappa$); as $r\mid\iota$, the results
$A_{\nu_1}=A+\iota\nu_1$ and $B_{\nu_1}=B+\iota\nu_1$ are units, and we put
$\beta_{\nu_1}=B_{\nu_1}/A_{\nu_1}\in\U_{P_{\bar s}}$. As $u_P$ runs over $\U_P$, $X=u_PA_{\nu_1}$ runs over
$\U_{P_{\bar s}}$ and $u_PB_{\nu_1}=\beta_{\nu_1}X$; as $\nu_2$ runs over $\Z/e\Z$, $Z=u_e(a_e+r^j\nu_2)$ runs over
$\Z/e\Z$ (as $r\nmid e$) and $u_e(b_e+r^j\nu_2)=Z+u_e\delta_e$; and $v$ is the image of $u_S$ in $\U_m$. So
\eqref{reduced} reads
\begin{equation}\label{intermediate}
 \Phi_A(X,Z,v)=\Phi_B(\beta_{\nu_1}X,\,Z+u_e\delta_e,\,v)
\end{equation}
for all $\nu_1\in\Z/r^\kappa\Z$, $X\in\U_{P_{\bar s}}$, $u_e\in\U_e$, $Z\in\Z/e\Z$, and $v\in\U_m$. Step~1
shows that $\delta_e\in\{0,e/2\}$, Steps~2--5 that for $\delta_e=0$ both $\beta_{\nu_1}$ and $\gamma$ are one
power of $p$, and Step~6 that $\delta_e\ne e/2$.

\emph{Step 1: $2\delta_e=0$.} Fix $\nu_1$. Comparing \eqref{intermediate} for $u_e,u'_e\in\U_e$, with
$Y=\beta_{\nu_1}X$ and $Z'=Z+u_e\delta_e$, gives $\Phi_B(Y,Z',v)=\Phi_B(Y,Z'+(u'_e-u_e)\delta_e,v)$ for all
$Y,Z',v$. As in Step~3 of the proof of Proposition~\ref{prop:basenorm}, now with $D=e\mid p^\Lambda-1$ (as $f\mid\Lambda$), the
set $\mathcal Y=\{Y/P_{\bar s}+v\alpha'_B/m\}$, stable under every prime $\ell\mid e$ (as $\ell\nmid P_{\bar s}m$),
and $\Phi_B$ not constant (Proposition~\ref{prop:detect}), Lemmas~\ref{lem:diffunits} and~\ref{lem:noperiod}
give $\delta_e=0$, or $e$ even and $\delta_e=e/2$.

\emph{Step 2: the ratio identity when $\delta_e=0$.} Let $\xi\in X(t_A)$, and let $\eta=\eta_P\eta_e$ be any
character as in Lemma~\ref{lem:sharedaux} with $D_1=P_{\bar s}e$. Multiply \eqref{intermediate}, at
$Z=(e/\cond_e)w_e$, by $\overline{\eta_P}(X)\overline{\eta_e^{*}}(w_e)\bar\xi(v)$ and sum over $X\in\U_{P_{\bar s}}$,
$w_e\in\U_{\cond_e}$, and $v\in\U_m$. As $\bar s\ge1$, $\cond_P=P_{\bar s}$ and $\eta_P^{*}=\eta_P$, so the
left side is $c_{t_A}(\eta,\xi)$; after $X\mapsto\beta_{\nu_1}^{-1}X$, the right side gives
$\eta_P(\beta_{\nu_1})\,c_{t_B}(\eta,\xi)=\eta_P(\beta_{\nu_1})\,\xi(\gamma)\,c_{t_A}(\eta,\xi)$ by
Proposition~\ref{prop:detect}, as $t_A,t_B$ have the same type, layer, and norm order. As $c_{t_A}(\eta,\xi)\ne0$,
\begin{equation}\label{ratios}
 \eta_P(\beta_{\nu_1})\,\xi(\gamma)=1
\end{equation}
for every $\nu_1$, every $\xi\in X(t_A)$, and every such $\eta$.

\emph{Step 3: $\beta_{\nu_1}$ does not depend on $\nu_1$.} As $A_{\nu_1}\equiv A$ and $B_{\nu_1}\equiv B\pmod r$,
$\beta_{\nu_1}/\beta_0$ lies in the kernel of $\U_{P_{\bar s}}\to\U_r$, a cyclic $r$-group, and
$\eta_P(\beta_{\nu_1}/\beta_0)=1$ by \eqref{ratios}. As $\eta_P$ is primitive (Lemma~\ref{lem:sharedaux}), it
is nontrivial on the subgroup of order $r$ of this cyclic group, namely $\ker(\U_{P_{\bar s}}\to\U_{P_{\bar s}/r})$
(note $\kappa+\bar s\ge2$), and hence faithful on the cyclic group. So $\beta_{\nu_1}=\beta_0=:\beta$, and
$B+\iota\nu_1=\beta(A+\iota\nu_1)$ for $\nu_1=0,1$ gives
\begin{equation}\label{betacong}
 B=\beta A,\qquad (\beta-1)\,\iota\equiv0\pmod{P_{\bar s}}.
\end{equation}

\emph{Step 4: an exponent $h\ge0$ with $\beta\equiv p^h\pmod{P_{\bar s}}$, $\gamma\equiv p^h\pmod m$, and
$p^h\equiv1\pmod e$.}

\emph{(4a) $t_A,t_B$ ordinary of layer $s$.} Then $\iota=r^s$ and $P_{\bar s}=P_s$, so \eqref{betacong} says
$\beta\in J_s$, and $\beta\equiv q^i\pmod{P_s}$ for some $i\ge0$ (Definition~\ref{def:layer}). For $\xi$ and
$\eta$ as in Step~2, $\eta_e(q)=1$ as $q\equiv1\pmod e$, so
$\eta_P(\beta)=\eta(q)^i=\eta(p)^{fi}=\xi(p)^{-fi}=\xi(q)^{-i}$, and \eqref{ratios} becomes $\xi(\gamma q^{-i})=1$ for every
$\xi\in X(t_A)$, which is $X_s(m)$, or $X_s^{I(m)}(m)$ if $q=4$. By Lemma~\ref{gen},
$\gamma\equiv q^{i+r^si'}\pmod m$ for some $i'\ge0$. Put $h=f(i+r^si')$. As $q^{r^s}\equiv1\pmod{P_s}$,
$p^h\equiv q^i\equiv\beta\pmod{P_s}$; also $p^h\equiv\gamma\pmod m$ and $p^h\equiv1\pmod e$.

\emph{(4b) $t_A,t_B$ of depth $j<k$, and $q\ne4$.} Here $\ord_m(q)=r^{\bar s}$, so $\bar s$ is the maximal
exponent of Lemma~\ref{gen}, and $X(t_A)=X_{\bar s}(m)$. For fixed $\xi$, the characters $\eta$ form a coset of
the group of characters trivial on $\langle p,-1\rangle$ (Lemma~\ref{lem:sharedaux}), and by \eqref{ratios} they
all take the same value $\eta_P(\beta)=\eta(\beta,1)$ at $(\beta,1)\in\U_{P_{\bar s}}\times\U_e=\U_{P_{\bar s}e}$. So
every character trivial on $\langle p,-1\rangle$ is trivial at $(\beta,1)$, and, a subgroup of a finite abelian
group being the intersection of the kernels of the characters trivial on it, $(\beta,1)=p^h(-1)^\epsilon$ in
$\U_{P_{\bar s}e}$ for some $h\ge0$ and $\epsilon\in\{0,1\}$. Then
$\eta_P(\beta)=\eta(p)^h\eta(-1)^\epsilon=\xi(p)^{-h}(-\xi(-1))^\epsilon$, and \eqref{ratios} becomes
$\xi(\gamma\,p^{-h}(-1)^\epsilon)=(-1)^\epsilon$ for $\xi\in X_{\bar s}(m)$. Applied to $\xi$ and $\xi^2$, both in
$X_{\bar s}(m)$ (Lemma~\ref{lem:square}(i)), this gives $(-1)^{2\epsilon}=(-1)^\epsilon$, so $\epsilon=0$. Then
$\xi(\gamma p^{-h})=1$ on $X_{\bar s}(m)$, and Lemma~\ref{gen} (with $\bar s$ maximal) gives $\gamma\equiv p^h\pmod m$.
Moreover $\beta\equiv p^h\pmod{P_{\bar s}}$ and $p^h\equiv1\pmod e$, as $(\beta,1)=p^h$.

\emph{(4c) $t_A,t_B$ of depth $j<k$, and $q=4$.} Then $e=1$, and $2$ generates $\U_{P_{\bar s}}$, so
$\beta=2^h$ for some $h\ge0$. The character $\eta=\eta_P$ is unique, with $\eta_P(2)=\xi(2)^{-1}$, so
\eqref{ratios} says $\xi(\gamma2^{-h})=1$ for all $\xi\in X(t_A)=X_{\bar s}^{I(m)}(m)$, and Lemma~\ref{gen} with
the parity condition gives $\gamma\equiv2^h\pmod m$.

\emph{Step 5: conclusion when $\delta_e=0$.} By Step~4 and \eqref{betacong}, $B=\beta A\equiv p^hA\pmod{P_{\bar s}}$,
$b_e=a_e\equiv p^ha_e\pmod e$, and $\alpha'_B=\gamma\alpha'_A\equiv p^h\alpha'_A\pmod m$, so
$r^jt_B=p^hr^jt_A$. Also $p^h\equiv1\pmod e$, and $\iota(p^h-1)\equiv\iota(\beta-1)\equiv0\pmod{P_{\bar s}}$ by
\eqref{betacong}. This is the main assertion.

\emph{Step 6: $\delta_e=e/2$ is impossible.} Then $e$ is even, so $p$ is odd and $q\ne4$. The $e$-coordinates
$z_A,z_B$ of $t_A,t_B$ satisfy $r^j(z_B-z_A)=b_e-a_e\equiv e/2\pmod e$, hence $z_B-z_A\equiv e/2\pmod e$, as $r$
is odd. Let $t_A=a_0/M$ and $t_B=b_0/M$. As $x/P+z/e+y/S=(xeS+zPS+yPe)/M$, we get
$b_0-a_0\equiv\tfrac e2PS\equiv\tfrac e2\pmod e$, since $PS$ is odd; as $v_2(e)=v_2(d)$, this gives
$v_2(b_0-a_0)=v_2(d)-1$, which for $f$ odd contradicts Lemma~\ref{lem:valdata}(iii) as in Step~(5a) of the
proof of Proposition~\ref{prop:basenorm}.

Let $f$ be even. As $u_e\,e/2\equiv e/2\pmod e$, \eqref{intermediate} reads
$\Phi_A(X,Z,v)=\Phi_B(\beta_{\nu_1}X,Z+e/2,v)$. Lemma~\ref{lem:halfshift} in the variable $Z$, with $D=e$,
$y_A=X/P_{\bar s}+v\alpha'_A/m$, and $y_B=\beta_{\nu_1}X/P_{\bar s}+v\alpha'_B/m$, yields, after the substitutions
$2X\mapsto X$, $2v\mapsto v$ ($P_{\bar s}$ and $m$ are odd),
\[
 \hat\Phi_A(X,Z,v)=\hat\Phi_B(\beta_{\nu_1}X,Z,v),\qquad
 \hat\Phi_A(X,Z,v)=F_\Lambda\Bigl(\frac X{P_{\bar s}}+\frac Z{e/2}+\frac{v\alpha'_A}m\Bigr),
\]
on $\U_{P_{\bar s}}\times\Z/(e/2)\Z\times\U_m$, with $\hat\Phi_B$ defined likewise by $\alpha'_B$. This is
\eqref{intermediate} with $\delta_e=0$ and $e/2$ in place of $e$. As Lemma~\ref{lem:sharedaux} and
Proposition~\ref{prop:detect} hold for $e/2$ and $D_1=P_{\bar s}e/2$, and $q\equiv1\pmod{e/2}$, Steps~2, 3, and
(4a) or (4b) apply with $e/2$ in place of $e$: $\beta_{\nu_1}=\beta$ for all $\nu_1$, and there is $h\ge0$ with
$\beta\equiv p^h\pmod{P_{\bar s}}$, $\gamma\equiv p^h\pmod m$, and $p^h\equiv1\pmod{e/2}$. As $F_\Lambda(p^hW)=F_\Lambda(W)$
(Lemma~\ref{lem:weights}(i)), $\Phi_B(\beta X,Z',v)=\Phi_A(X,\pi Z',v)$ with $\pi=p^{-h}\in\U_e$, and
\eqref{intermediate} becomes $\Phi_A(X,Z,v)=\Phi_A(X,\pi(Z+e/2),v)$ for all $X,Z,v$, where
$\pi\equiv1\pmod{e/2}$. If $\pi\equiv1\pmod e$, then $e/2$ is a nonzero period of $\Phi_A$ in $Z$,
contradicting Lemma~\ref{lem:noperiod} with $D=e$, as $\Phi_A$ is not constant. Otherwise
$\pi\equiv1+e/2\pmod e$; as $\pi$ is odd, $4\mid e$. For even $Z=2Z'$ this gives
$\pi(Z+e/2)\equiv Z+e/2+Z'e+(e/2)^2\equiv Z+e/2\pmod e$ (as $4\mid e$), so $Z'\mapsto\Phi_A(X,2Z',v)=\hat\Phi_A(X,Z',v)$ has the
nonzero period $e/4$ modulo $e/2$. By Lemma~\ref{lem:noperiod} with $D=e/2$, $\hat\Phi_A$ would be constant,
contradicting Proposition~\ref{prop:detect} for the modulus $P_{\bar s}e/2$.

\emph{Consequences.} In case (i), $\iota=r^s$ and $P_{\bar s}=r^{\kappa+s}$, so $r^\kappa\mid p^h-1$; with
$e\mid p^h-1$ this gives $d\mid p^h-1$, hence $f\mid h$ (Lemma~\ref{lem:aux}(i)), and $t_B=p^ht_A=q^{h/f}t_A$ as
$j=0$. In case (ii), $\iota=r^k$ and $P_{\bar s}=r^{\kappa+k-j}$, so
$r^\kappa\mid r^j(p^h-1)$; with $e\mid p^h-1$ this gives $d\mid r^j(p^h-1)$.
\end{proof}

\subsection{Depth \texorpdfstring{$k$}{k}}
\begin{prop}\label{prop:depthK}
Let $j=k$ and $q\ne4$. Then $r^kt_B=p^hr^kt_A$ and $d\mid r^k(p^h-1)$ for some $0\le h<f$.
\end{prop}

\begin{proof}
Here $m=1$ and $\Lambda=f$. Write $r^kt_A=A/d$ and $r^kt_B=B/d$; as the $P$-coordinates are units, $r\nmid A$ and
$r\nmid B$. By Lemma~\ref{lem:weights}(i), $F_f(X/d)=s_p([X]_d)/(p-1)$, and \eqref{reduced} reads
\begin{equation}\label{base}
 s_p\bigl([u(A+r^k\nu)]_d\bigr)=s_p\bigl([u(B+r^k\nu)]_d\bigr)\qquad(u\in\U_d,\ \nu\in\Z/d\Z).
\end{equation}
Put $d_0=\gcd(d,r^k)=r^{\min(\kappa,k)}$, and let $\mathcal S=\{X\in\Z/d\Z:X\equiv1\pmod{d_0}\}$; note that
$\{1+r^k\nu:\nu\in\Z/d\Z\}=\mathcal S$, since $r^k\Z/d\Z=d_0\Z/d\Z$.

\emph{Normalization.} Choose $\nu_0$ with $A_0=A+r^k\nu_0\equiv1\pmod e$ (as $r\nmid e$); as $r\nmid A$, $A_0$
is a unit modulo $d$. Replacing $(A,B)$ by $u_0(A+r^k\nu_0,B+r^k\nu_0)$ with $u_0=A_0^{-1}$ preserves
\eqref{base} (apply \eqref{base} with $uu_0$ and $\nu_0+u_0^{-1}\nu$ in place of $u$ and $\nu$), so we may
assume $A=1$. Then \eqref{base} at $u=1$, $\nu=0$ gives $s_p([B]_d)=1$, so $B\equiv p^h\pmod d$ for some
$0\le h<f$. Put $\Delta=p^h-1$.

\emph{No period on a coset.} We claim: if $\tau\in d_0\Z/d\Z$ satisfies $s_p([X+\tau]_d)=s_p([X]_d)$ for all
$X\in p^h\mathcal S$, then $\tau=0$. Multiplication by $p$ preserves $s_p([\,\cdot\,]_d)$, since it permutes the
digits cyclically; so if $\tau$ is such a period on $p^h\mathcal S$, then $p^{-h}\tau$ is one on $\mathcal S$,
and it suffices to treat $h=0$. The set of such $\tau$ is a subgroup of $d_0\Z/d\Z$, generated by a divisor $\tau_0$ of $d$ with
$d_0\mid\tau_0$. If $\tau_0<d$, then $\tau_0\le d/2$, and $X=1-\tau_0\in\mathcal S$ satisfies
$s_p([X]_d)=s_p([X+\tau_0]_d)=s_p(1)=1$, which is impossible: if $\tau_0=1$, then $[X]_d=0$ has digit sum
$0$, and otherwise $[X]_d=1+d-\tau_0$ satisfies $p^{f-1}<(p^f+1)/2\le1+d-\tau_0<d$, so it is not a power of
$p$ and its digit sum is not $1$.

\emph{The periods.} Let $u,u'\in\U_d$ with $u\equiv u'\equiv1\pmod{d_0}$. Then $u\mathcal S=\mathcal S$, so by
\eqref{base} with $A=1$, $B=1+\Delta$, we have $s_p([X]_d)=s_p([X+u\Delta]_d)$ for all $X\in\mathcal S$. Put
$Y=X+u\Delta$; as $u\Delta\equiv\Delta\pmod{d_0}$, $Y$ runs over $p^h\mathcal S$, and
$s_p([Y]_d)=s_p([X]_d)=s_p([Y+(u'-u)\Delta]_d)$. By the claim, $(u'-u)\Delta\equiv0\pmod d$. By
Lemma~\ref{lem:diffunits} (with $D=d$, $D_0=d_0$), $d\mid d_0\Delta$ if $d$ is odd and $d\mid2d_0\Delta$ if
$d$ is even. In both cases $d\mid2r^k\Delta$.

\emph{Exclusion of the half-period.} Suppose $d\nmid r^k\Delta$. Then $d$ is even, $p$ is odd,
$r^k\Delta\equiv d/2\pmod d$, and so $r^k(p^{-h}-1)=-p^{-h}r^k\Delta\equiv d/2\pmod d$, as $-p^{-h}$ is odd.
Multiplying the argument on the right of \eqref{base} by $p^{-h}$, which does not change digit sums, and using
$p^{-h}u(p^h+r^k\nu)=u(1+r^k\nu)+u\nu\,d/2\equiv u(1+r^k\nu)+\nu\,d/2\pmod d$ (as $u$ is odd), we get
\[
 s_p\bigl([u(1+r^k\nu)]_d\bigr)=s_p\bigl([u(1+r^k\nu)+\nu\,d/2]_d\bigr)\qquad(u\in\U_d,\ \nu\in\Z/d\Z).
\]
Choose $u\in\U_d$ with $u\equiv2\pmod{r^\kappa}$ and $u\equiv1\pmod e$. Then $2u^{-1}\in\mathcal S$, so
$2u^{-1}=1+r^k\nu$ for some $\nu$, and $\nu$ is odd because $2u^{-1}$ is even and $d$ is even. So $u(1+r^k\nu)=2$
and we obtain $s_p(2)=s_p([2+d/2]_d)$, where $2+d/2<d$. The base-$p$ digits of $d/2=(p^f-1)/2$ are all equal
to $(p-1)/2$. If $p\ge5$, adding $2$ produces no carry, and $s_p(2+d/2)=f(p-1)/2+2>2=s_p(2)$. If $p=3$, then
$f\ge3$ (since $r\mid d$ excludes $q=3,9$), $d/2=11\cdots1$ in base $3$, and $2+d/2$ has digits $0,2,1,\dots,1$
from the lowest, so $s_3(2+d/2)=f>2$. Both cases contradict the displayed equality. Hence $d\mid r^k\Delta$.

\emph{Conclusion.} With the normalization undone, $u_0(B+r^k\nu_0)\equiv p^hu_0(A+r^k\nu_0)$, so
$B\equiv p^hA+(p^h-1)r^k\nu_0\equiv p^hA\pmod d$, as $d\mid r^k(p^h-1)$. Thus $r^kt_B=p^hr^kt_A$.
\end{proof}

\section{Proofs of the main results}\label{sec:proofs}

We prove Theorem~\ref{thm:C}, Proposition~\ref{f4counter}, and Corollary~\ref{fields}, and determine the sizes
of coincidence classes.

\subsection{Two families of equal Gauss sums}
\begin{lem}\label{lem:f4value}
Let $q=4$, $n\ge1$ arbitrary, and let $\rho$ be a nontrivial character of $\F_{4^n}^\times$ which is trivial on
$\F_{2^n}^\times$. Then $G_{\psi_0}(\rho)=2^n$.
\end{lem}

\begin{proof}
This is a case of Stickelberger's evaluation of semiprimitive Gauss sums \cite{BEW1998}; we include a
proof. Write $\mathrm{T}=\Tr_{\F_{4^n}/\F_2}$, so that $\psi_0(\Tr x)=(-1)^{\mathrm T(x)}$, and group $\F_{4^n}^\times$
into the cosets $C=x\F_{2^n}^\times$, on which $\rho$ is constant. As
$\mathrm T(xy)=\Tr_{\F_{2^n}/\F_2}\bigl(y\,\Tr_{\F_{4^n}/\F_{2^n}}(x)\bigr)$ for $y\in\F_{2^n}$,
$\Upsilon(C)=\sum_{y\in\F_{2^n}^\times}(-1)^{\mathrm T(xy)}$ is $2^n-1$ if $\Tr_{\F_{4^n}/\F_{2^n}}(x)=x+x^{2^n}=0$,
that is, if $x\in\F_{2^n}^\times$, and $-1$ otherwise. So $\Upsilon(C)+1$ is $2^n$ for the identity coset and
$0$ for the others. As $\rho$ is a nontrivial character of $\F_{4^n}^\times/\F_{2^n}^\times$, $\sum_C\rho(C)=0$, and
$G_{\psi_0}(\rho)=\sum_C\rho(C)\Upsilon(C)=\sum_C\rho(C)(\Upsilon(C)+1)=2^n$.
\end{proof}

\begin{lem}\label{lem:lift}
Let $r\mid d$, and let $t_A,t_B$ have the same depth $j$ and satisfy $r^jt_B=p^hr^jt_A$ and
$d\mid r^j(p^h-1)$. Then for every $\nu\in\Z/d\Z$ there is $i\ge0$ with $t_B+\nu/d=p^i(t_A+\nu/d)$. Consequently
$G_{\psi_0}(\chi_A\cdot(\sigma\circ\N))=G_{\psi_0}(\chi_B\cdot(\sigma\circ\N))$ for every $\sigma$, and $t_A,t_B$ are
valuation equivalent.
\end{lem}

\begin{proof}
Put $T_A=t_A+\nu/d$ and $T_B=t_B+\nu/d$. Then
$r^jT_B=p^hr^jt_A+r^j\nu/d=p^hr^jT_A-(p^h-1)r^j\nu/d=p^hr^jT_A$, as $d\mid r^j(p^h-1)$. So
$T_B\in p^hT_A+r^{-j}\Z/\Z$. The fraction $p^hT_A$ has depth $j$, so by Lemma~\ref{lem:collapse}(i)
$T_B=Q_j^ip^hT_A$ for some $i$, with $Q_j$ a power of $p$. The Gauss sums agree by
Lemma~\ref{lem:galois}(ii), and valuation equivalence follows from Lemma~\ref{lem:valdata}(i).
\end{proof}

\begin{lem}\label{lem:nonrel}
Let $r\mid d$, and let $t_A,t_B$ be as in Lemma~\ref{lem:lift} but not relatively conjugate. Then $f\nmid h$,
and with $g=\gcd(f,h)$, a proper divisor of $f$,
\[
 \frac{p^f-1}{p^g-1}=r^a\qquad\text{for some }1\le a\le j.
\]
\end{lem}

\begin{proof}
If $f\mid h$, then $p^h=q^{h/f}$, and $t_B\in q^{h/f}t_A+r^{-j}\Z/\Z$, which is the relative orbit of
$q^{h/f}t_A$ under $Q_j$ (Lemma~\ref{lem:collapse}(i)); so $t_B$ would be relatively conjugate to $t_A$.
Hence $g<f$. Since $\gcd(d,p^h-1)=p^{\gcd(f,h)}-1=p^g-1$, the divisibility $d\mid r^j(p^h-1)$ implies that
$d/(p^g-1)$ divides $r^j$, and it is larger than $1$.
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:val}}{Proof of Theorem C(a)}}
\emph{The relations are sufficient.} Under (F), by Lemma~\ref{lem:valdata}(iv). Under (S), both $\cV_{t_A}$ and
$\cV_{t_B}$ are identically $nf/2$, as in the proof of Lemma~\ref{lem:constant}(i). Under (D), by
Lemma~\ref{lem:lift}. Under (H), regularity gives $\ord_\ell(9)=n$, and Proposition~\ref{prop:rigidval} applies.

\emph{The relations are necessary.} Let $t_A,t_B$ be regular and valuation equivalent. If $r\nmid d$, every
regular fraction is of base--norm type, and Proposition~\ref{prop:basenorm} gives (F), (S), or its case (iii);
in the last case $q=9$, $r=3$ by Lemma~\ref{lem:rigidprimes}(i), $k$ is even by Proposition~\ref{prop:rigidval}
(as $\ord_\ell(9)=n$ by regularity), and with $x=a_d$ we obtain (H).

Let $r\mid d$. If $q=4$ and $t_A\in\cC$, then $t_B\in\cC$ by Lemma~\ref{depthcomparison}(i), which is (S).
Otherwise, by Lemma~\ref{depthcomparison}(ii) and (iii), $t_A$ and $t_B$ have the same norm order and are both
ordinary of the same layer $s$ or both of the same depth $j$. For $s=0$ they are of base--norm type, and
Proposition~\ref{prop:basenorm} gives (F), as its case (ii) is excluded and its case (iii) needs $q=9$, which
is incompatible with $r\mid d$. For $s\ge1$, Proposition~\ref{prop:ordinary}(i) gives (F). For depth $j<k$,
Proposition~\ref{prop:intermediate}, with its part (ii), gives (D). For depth $k$, $q\ne4$ by Lemma~\ref{lem:Cshared}, and
Proposition~\ref{prop:depthK} gives (D). \qed

\subsection{\texorpdfstring{Proof of Theorem~\ref{main} and~\ref{thm:Cc}}{Proof of Theorem C(b) and (c)}}
Let $\psi=\psi_0(c\,\cdot)$ with $c\in\F_q^\times$; for $c=1$ this is $\psi_0$. For every character $\rho$ of
$\F_{q^n}^\times$ we have $G_\psi(\rho)=\rho(c)^{-1}G_{\psi_0}(\rho)$ (Lemma~\ref{lem:galois}(iii)), and
$(\chi\cdot(\sigma\circ\N))(c)=\chi(c)\sigma(c^n)$. Twisted Gauss sums of regular characters are nonzero
(Lemma~\ref{lem:galois}(iv)).

\emph{Each of (F), (S), and (D) gives equal twisted Gauss sums for $\psi_0$.} Under (F),
$\chi_B\cdot(\sigma\circ\N)=(\chi_A\cdot(\sigma\circ\N))^{q^i}$, and Lemma~\ref{lem:galois}(ii) applies. Under (S),
all twisted Gauss sums of both characters for $\psi_0$ equal $2^n$ by Lemma~\ref{lem:f4value}, as the twists
$t+\nu/3$ are nontrivial and satisfy $(2^n+1)(t+\nu/3)=0$ ($3\mid2^n+1$ for odd $n$). Under (D), by
Lemma~\ref{lem:lift}.

Now suppose the twisted Gauss sums of $\chi_A,\chi_B$ for $\psi$ agree. By Lemma~\ref{lem:valdata}(i) and
Theorem~\ref{thm:val}, one of (F), (S), (D), and (H) holds, and (H) is excluded by
Proposition~\ref{prop:rigidgauss}. So the twisted Gauss sums for $\psi_0$ agree, and comparing the sums for $\psi$
and $\psi_0$ at $\sigma=1$ gives $\chi_A(c)=\chi_B(c)$. With the previous paragraph, for $c=1$ this proves (b), and
for general $c$ one direction of (c). Conversely, if the twisted Gauss sums for $\psi_0$ agree and $\chi_A(c)=\chi_B(c)$, then those for
$\psi$ agree, as the factors $\chi(c)^{-1}\sigma(c^n)^{-1}$ agree. \qed

\subsection{Proof of Proposition~\ref{f4counter}}
Let $m_0=(2^n+1)/3$, the order of $\theta$; then $m_0\ge11$ and $m_0$ is odd. For $i\ge1$,
$\gcd(2^n+1,4^i-1)=2^{\gcd(n,i)}+1$ (as $n$ is odd). If $\theta^{4^i}=\theta$ with $n\nmid i$, then $m_0$
divides $2^g+1$ with $g=\gcd(n,i)\le n/3$, which is impossible because $2^{n/3}+1<(2^n+1)/3$ for $n\ge5$.
So $\theta$ and $\theta^{-1}$ are regular. If $\theta^{-1}=\theta^{4^i}$, then $\theta^{4^{2i}}=\theta$, so
$n\mid2i$, $n\mid i$, and $\theta^{-1}=\theta$, impossible as $m_0>2$. As $\F_4^\times$ is generated by
$\gamma^{(4^n-1)/3}$ for a generator $\gamma$ of $\F_{4^n}^\times$, and $m_0\mid(4^n-1)/3=(2^n-1)m_0$, $\theta$ is
trivial on $\F_4^\times$. The characters $\theta^{\pm1}\cdot(\sigma\circ\N)$ are nontrivial, as twisting
preserves regularity (\S\ref{ss:stickelberger}), and trivial on $\F_{2^n}^\times$, as their fractions
$\pm3a/(2^n+1)+\nu/3$, where $3a/(2^n+1)$ is the fraction of $\theta$, are killed by $2^n+1$. By Lemma~\ref{lem:f4value} their canonical Gauss sums equal $2^n$,
and $G_{\psi_0(c\,\cdot)}(\rho)=\rho(c)^{-1}2^n$ with $\rho(c)=\theta(c)^{\pm1}\sigma(\N c)=\sigma(c^n)$.
\qed

\subsection{The exceptional fields}
\begin{lem}\label{geom}
Let $X>1$, $v>1$ be integers and $r$ an odd prime with $1+X+\dots+X^{v-1}=r^a$. Then $v$ is a prime dividing
$r-1$.
\end{lem}

\begin{proof}
For a prime $s\mid v$, $\Phi_s(X)=1+X+\dots+X^{s-1}>1$ divides $1+X+\dots+X^{v-1}$, so it is a positive power
of $r$. If $s=r$, then $X^r\equiv1\pmod r$ gives $X\equiv1\pmod r$, and lifting the exponent gives
$v_r(\Phi_r(X))=v_r(r)=1$, whereas $\Phi_r(X)>r$; so $s\ne r$. If $X\equiv1\pmod r$, then $\Phi_s(X)\equiv s\not\equiv0$;
so $X\not\equiv1$, and $X^s\equiv1\pmod r$ shows that $X$ has order $s$ modulo $r$. Hence every prime divisor of
$v$ equals $\ord_r(X)$, so $v$ is a power of $s$, and $s\mid r-1$. If $s^2\mid v$, then
$1+X^s+\dots+X^{s(s-1)}=(X^{s^2}-1)/(X^s-1)>1$ divides $1+X+\dots+X^{v-1}$ but is congruent to $s$ modulo $r$,
a contradiction. So $v=s$.
\end{proof}

\begin{prop}\label{prop:excfields}
Suppose $q\ne4$ and $(p^f-1)/(p^g-1)=r^a$ with $g$ a proper divisor of $f$ and $1\le a\le k$, and put $v=f/g$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $v$ is a prime dividing $r-1$, $q\le(n-1)^2$, and if $q$ is odd, then $v\ge3$ and $q\le(n-1)^{3/2}$.
The bound $(n-1)^2$ is attained, for instance, at $(q,n)=(16,5)$, $(256,17)$, and $(64,9)$.
\item If $n=3^k$, then $q=64$ and $k\ge2$.
\end{enumerate}
\end{prop}

\begin{proof}
(i) Lemma~\ref{geom} with $X=p^g$. Since $r^a\le n$, $X^{v-1}<1+X+\dots+X^{v-1}\le n$, so $X^{v-1}\le n-1$ and
$q=X^v\le(n-1)^{v/(v-1)}\le(n-1)^2$. If $p$ is odd, the sum of $v$ odd terms is the odd number $r^a$, so $v$
is odd, $v\ge3$, and $v/(v-1)\le3/2$. At $(16,5)$, $(256,17)$, and $(64,9)$: $15/3=5$, $255/15=17$, and
$63/7=9$. (ii) Here $v\mid2$, so $v=2$ and $p^g+1=3^a$. Then
$p=2$. If $g=1$, then $q=4$, which is excluded. If $g\ge2$, then $2^g\equiv-1\pmod3$ forces $g$ odd, so $g\ge3$,
and $3^a\equiv1\pmod8$ forces $a$ even. Then $2^g=(3^{a/2}-1)(3^{a/2}+1)$ is a product of two powers of $2$
differing by $2$, so they are $2$ and $4$, $a=2$, $g=3$, and $q=2^6=64$; and $a\le k$.
\end{proof}

\subsection{Proof of Corollary~\ref{fields}}
\begin{proof}[Proof of Corollary~\ref{fields}]
By Theorem~\ref{thm:Cc}, a pair with equal twisted Gauss sums for $\psi$ has equal twisted Gauss sums for
$\psi_0$, and then equal twisted valuation data (Lemma~\ref{lem:valdata}(i)). By Theorem~\ref{thm:val}, a
\emph{non-relative} pair (one not relatively conjugate) with equal twisted valuation data comes from relation (S), (D), or (H). Relation (S) needs $q=4$; relation
(H) needs $q=9$ and $n\ge9$; and by Lemma~\ref{lem:nonrel} a non-relative pair in relation (D) needs the
condition of (i).

(i) If $q=4$, the regular fractions killed by $2^n+1$ are those not killed by
$\gcd(2^n+1,4^{n/r}-1)=2^{n/r}+1$; they form $(2^n-2^{n/r})/n\ge2$ relative orbits, and any two of these orbits
give a non-relative coincidence by relation (S) and Theorem~\ref{main}. If $q\ne4$, a non-relative
coincidence for $\psi_0$ comes from relation (D), by Theorem~\ref{main}, and Lemma~\ref{lem:nonrel} gives the
condition. Conversely, if $(p^f-1)/(p^g-1)=r^a$ with $g\mid f$, $g<f$, and
$1\le a\le k$, then $r\mid d$, and $t_A=1/(r^kd)$, $t_B=p^g/(r^kd)$ have unit $P$-coordinates and norm order
$1$, so they are regular of depth $k$. They satisfy relation (D) with $j=k$, $h=g$, since
$d=r^a(p^g-1)\mid r^k(p^g-1)$. They are not relatively conjugate: otherwise $r^kt_B=q^ir^kt_A=r^kt_A$, i.e.
$p^g\equiv1\pmod d$, contradicting $\ord_d(p)=f$.

(ii) By the first paragraph it suffices to show that $q\ne4$, that we are not in the configuration $q=9$,
$n\ge9$ of relation (H), and that $q$ violates the condition of (i).
For prime $q$: $q\ne4,9$, and $f=1$ has no proper divisor.
For large $q$: $q=4$ violates $q>(n-1)^2$ for $n\ge3$, and $q=9$ with $n\ge9$ violates it as well as
$q>(n-1)^{3/2}$, since $9\le(n-1)^{3/2}$ for $n\ge9$; and the fields of (i) violate the bounds by
Proposition~\ref{prop:excfields}(i).

(iii) Equal restrictions mean $a\equiv b\pmod d$, where $t_A=a/M$, $t_B=b/M$. Relation (S) needs $q=4$. In
relation (H), $a-b\equiv-4R\equiv4\pmod 8$, as $8\mid M/\ell$ and $R$ is odd; so the restrictions differ. In
relation (D), with $t_A=x_A/P+z_A/e+y_A/S$ we have $a\equiv x_AeS+z_APS+y_APe\pmod M$, and similarly for $b$; as
$eS$ is a unit modulo $r^\kappa$ and $PS$ a unit modulo $e$, equal restrictions mean $x_A\equiv x_B\pmod{r^\kappa}$
and $z_A\equiv z_B\pmod e$. The $P$-coordinate of $r^jt_B=p^hr^jt_A$ gives $x_B\equiv p^hx_A\pmod{r^{\kappa+k-j}}$,
hence $p^h\equiv1\pmod{r^\kappa}$, as $x_A$ is a unit. With $e\mid p^h-1$ (from $d\mid r^j(p^h-1)$) this gives
$d\mid p^h-1$, so $f\mid h$, and the pair is relatively conjugate by Lemma~\ref{lem:nonrel}. By the first
paragraph this proves the assertion for $q\ne4$. Let $q=4$. A non-relative coincidence for $\psi$ with equal
restrictions falls under relation (S) or (D), by Theorems~\ref{main} and~\ref{thm:Cc}, hence under (S) by
what we have just shown, so both characters lie in $\cC$. If $n=3$, the regular elements of $\cC$ are the fractions $A/9$ with $3\nmid A$, forming the two
relative orbits $A\equiv1$ and $A\equiv2\pmod3$, whose exponents $a=7A$ have different residues modulo $3$; so
there is no coincidence with equal restrictions. If $n\ge5$, Proposition~\ref{f4counter} gives a pair with
trivial restrictions and equal twisted Gauss sums for every $\psi$.
\end{proof}

\begin{rem}\label{rem:generator}
If $c$ generates $\F_q^\times$, then $\chi_A(c)=\chi_B(c)$ means equal restrictions to $\F_q^\times$. So, by
Theorem~\ref{thm:Cc} and Corollary~\ref{fields}(iii), for $q\ne4$ the twisted Gauss sums for $\psi_0(c\,\cdot)$
determine every regular character up to relative conjugacy, and for $q=4$ the non-relative coincidences for
$\psi_0(c\,\cdot)$ are the non-relative pairs in $\cC$ with equal restrictions.
\end{rem}

The \emph{canonical coincidence class} of a regular character $\chi$ is the set of regular $\chi'$ with
$G_{\psi_0}(\chi'\cdot(\sigma\circ\N))=G_{\psi_0}(\chi\cdot(\sigma\circ\N))$ for every $\sigma$; it is a union of
relative orbits (Lemma~\ref{lem:galois}(ii)). Its \emph{coincidence class} for $\psi_0(c\,\cdot)$, defined in the
same way, is the subset of the $\chi'$ with $\chi'(c)=\chi(c)$ (Theorem~\ref{thm:Cc}). Every nontrivial
additive character of $\F_q$ is $\psi_0(c\,\cdot)$ with $c\in\F_q^\times$, so the following corollary gives the
coincidence classes for every $\psi$.

\begin{cor}\label{cor:classsize}\label{cor:classsizepsi}
Let $q\ne4$, let $\chi$ be a regular character of $\F_{q^n}^\times$ with fraction $t$, of descent depth $j$
\textup{(}put $j=0$ if $t$ is ordinary or $r\nmid q-1$\textup{)}, and let $c\in\F_q^\times$. The coincidence
class of $\chi$ for $\psi_0(c\,\cdot)$ \textup{(}for $c=1$, its canonical coincidence class\textup{)} consists of
exactly $f/g$ relative orbits if $r\mid q-1$, $(p^f-1)/(p^g-1)=r^\kappa$ for a proper divisor $g$ of $f$
\textup{(}where $\kappa=v_r(q-1)$\textup{)}, $j\ge\kappa$, and $c\in\F_{p^g}^\times$; and of the relative orbit
of $\chi$ alone otherwise. In the first case $g$ is unique, $f/g$ is a prime dividing $r-1$, and the orbits are
those of $\chi,\chi^{p^g},\dots,\chi^{p^{f-g}}$. If $(p^f-1)/(p^g-1)=r^a$ for a proper divisor $g$ of $f$, then
$r\mid q-1$ and $a=\kappa$.
\end{cor}

\begin{proof}
\emph{The exceptional exponent.} Suppose $(p^f-1)/(p^g-1)=r^a$ with $g$ a proper divisor of $f$, and put
$X=p^g$ and $v=f/g$. Then $1+X+\dots+X^{v-1}=r^a$ with $a\ge1$, so $v$ is a prime dividing $r-1$ by
Lemma~\ref{geom}, and in particular $r\nmid v$. If $X\equiv1\pmod r$, then $1+X+\dots+X^{v-1}\equiv v\not\equiv0
\pmod r$, which is impossible. So $r\nmid p^g-1$; as $a\ge1$, this gives $r\mid d$, $a=v_r(p^f-1)=\kappa$, and $p^g-1=(q-1)/r^\kappa=e$, so
$g$ is determined by $p^g=e+1$. Moreover $r\mid(X-1)r^a=X^v-1$, $X\not\equiv1$, and $v$ is prime, so $p^g$
has order $v$ modulo $r$. Below, the \emph{exceptional case} means that $r\mid d$,
$(p^f-1)/(p^g-1)=r^\kappa$ for a proper divisor $g$ of $f$, and $j\ge\kappa$; then $v=f/g$.

\emph{Every member of the canonical class lies in one of the listed orbits.} Let $\chi'$, with fraction $t'$,
lie in the canonical class and not be relatively conjugate to $\chi$. By Theorem~\ref{main}, as relation (S)
needs $q=4$, relation (D) holds: $r\mid d$, $t$ and $t'$ have the same descent depth $j$, and $r^jt'=p^hr^jt$
and $d\mid r^j(p^h-1)$ for some $h\ge0$. By Lemma~\ref{lem:nonrel}, $g'=\gcd(f,h)$ is a proper divisor of $f$
with $(p^f-1)/(p^{g'}-1)=r^{a'}$ and $1\le a'\le j$. By the first step $a'=\kappa$, so we are in the exceptional
case, and $g'=g$ by uniqueness. So such a $\chi'$ exists only in the exceptional case, and otherwise the
canonical class is the relative orbit of $\chi$. In the exceptional case $g=g'$ divides $h$; write $h=gi+fw$
with $0\le i<v$ and $w\ge0$, so that $p^h=q^wp^{gi}$. As $r^j(t'-p^ht)=0$, $t'\in p^ht+r^{-j}\Z/\Z$, and $p^ht$
has depth $j$, being a unit multiple of $t$; by Lemma~\ref{lem:collapse}(i), $t'=Q_j^{i'}p^ht=q^{r^{k-j}i'+w}\,p^{gi}t$
for some $i'$, which is relatively conjugate to $p^{gi}t$.

\emph{The listed orbits lie in the canonical class and are distinct.} In the exceptional case let $0\le i<v$.
The fraction $p^{gi}t$ is regular of depth $j$, and the pair $(t,p^{gi}t)$ satisfies relation (D) with $h=gi$, as
$d=r^\kappa(p^g-1)$ divides $r^j(p^{gi}-1)$ for $j\ge\kappa$; so $p^{gi}t$ lies in the canonical class by
Theorem~\ref{main}. If $t=x/P+z/e+y/S$, the $P$-coordinate of $p^{gi}t$ is $p^{gi}x$, with $x$ a unit, and
relatively conjugate fractions have $P$-coordinates congruent modulo $r^\kappa$, as $q\equiv1\pmod{r^\kappa}$.
If $p^{gi}t$ and $p^{gi'}t$ with $0\le i<i'<v$ were relatively conjugate, then $p^{g(i'-i)}\equiv1\pmod r$, as
$\kappa\ge1$, contradicting the order $v$ of $p^g$ modulo $r$. So in the exceptional case the canonical class
consists of exactly $v=f/g$ relative orbits, those of the characters $\chi^{p^{gi}}$, $0\le i<v$.

\emph{The class for $\psi_0(c\,\cdot)$.} By Theorem~\ref{thm:Cc}, it consists of the members $\chi'$ of the
canonical class with $\chi'(c)=\chi(c)$. Relatively conjugate characters agree at $c$, as
$\chi^{q^i}(c)=\chi(c^{q^i})=\chi(c)$; so the class for $\psi_0(c\,\cdot)$ is a union of relative orbits of the
canonical class and contains the orbit of $\chi$. This proves the assertion outside the exceptional case. In
the exceptional case it remains to show, for $0<i<v$, that $\chi^{p^{gi}}(c)=\chi(c)$ if and only if
$c\in\F_{p^g}^\times$. Since $\F_q^\times=\{y^R:y\in\F_{q^n}^\times\}$, the restriction to $\F_q^\times$ of a
character with fraction $t'$ is trivial if and only if $Rt'=0$, so the order of the restriction is the additive
order of $Rt'$. The quotient $\chi^{p^{gi}}/\chi$ has fraction $(p^{gi}-1)t$. Write $t=x/P+z/e+y/S$, with $x$ a
unit modulo $P$ because $j\ge\kappa\ge1$. As $R=r^kS$ and $P=r^{\kappa+k}$,
\[
 R(p^{gi}-1)t=\frac{(p^{gi}-1)Sx}{r^\kappa}+\frac{(p^{gi}-1)r^kSz}{e}+(p^{gi}-1)r^ky
 =\frac{(p^{gi}-1)Sx}{r^\kappa},
\]
since $e=p^g-1$ divides $p^{gi}-1$. Here $r\nmid S$ (Lemma~\ref{lem:PeS}), $r\nmid x$, and $r\nmid p^{gi}-1$,
as $p^g$ has order $v$ modulo $r$ and $0<i<v$; so the restriction of $\chi^{p^{gi}}/\chi$ to the cyclic group
$\F_q^\times$ has exact order $r^\kappa$, and its kernel is the subgroup of order $d/r^\kappa=e=p^g-1$, which
is $\F_{p^g}^\times$ (as $g\mid f$). Hence $\chi^{p^{gi}}(c)=\chi(c)$ if and only if $c\in\F_{p^g}^\times$.
\end{proof}

Thus the exceptional coincidences of a class survive or disappear together, according as $c$ lies in
$\F_{p^g}$ or not. As $\F_{p^g}^\times$ is the subgroup of $r^\kappa$-th powers of
$\F_q^\times$, and $\kappa=1$ in prime degree (as $1\le\kappa\le j\le k=1$), this generalizes the observation after
Theorem~\ref{thm:A} that, for $q\ne4$, a non-relative descent coincidence
survives for $\psi_0(c\,\cdot)$ exactly when $c$ is an $n$-th power.

\section{Twists of rank two}\label{sec:quadraticaux}

We prove that twists of ranks one and two suffice (Theorem~\ref{thm:ranktwo}). Let $\psi$ be a nontrivial additive character of $\F_q$. For an integer $w\ge1$ prime
to $n$ let $E_w=\F_{q^w}$ and let $L_w=\F_{q^{nw}}$, the compositum of $\F_{q^n}$ and $E_w$. For a character
$\chi$ of $\F_{q^n}^\times$ and a character $\sigma$ of $E_w^\times$ put
\[
 \cG_w(\chi,\sigma)=\sum_{x\in L_w^\times}\chi(\N_{L_w/\F_{q^n}}x)\,\sigma(\N_{L_w/E_w}x)\,\psi(\Tr_{L_w/\F_q}x).
\]
The \emph{rank-$w$ data} of $\chi$ are the numbers $\cG_w(\chi,\sigma)$ for the characters $\sigma$ of $E_w^\times$
that are regular over $\F_q$ (all characters if $w=1$); for $w=1$ these are the twisted Gauss sums of
\S\ref{ss:notation}. The \emph{rank-$w$ ideal data} are the principal ideals generated by these numbers in
$\Z[\zeta_{p(q^{nw}-1)}]$. They do not depend on $\psi$ (Lemma~\ref{lem:galois}(iii)). For $w<n$ and regular $\chi$ these numbers are,
up to normalization, the $\mathrm{GL}_n\times\mathrm{GL}_w$ gamma factors of the associated cuspidal
representations \cite[Corollary~4.5]{YZ2021}
(\S\ref{ss:literature}); we do not use this.

\begin{lem}\label{lem:auxtransfer}
Let $w$ be prime to $n$, let $\chi_A,\chi_B$ be regular characters of $\F_{q^n}^\times$, and put
$\tilde\chi=\chi\circ\N_{L_w/\F_{q^n}}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\tilde\chi_A,\tilde\chi_B$ are regular characters of $L_w^\times$ over $E_w$, and if
$\tilde\chi_B=\tilde\chi_A^{q^{wi}}$ then $\chi_B=\chi_A^{q^{wi}}$.
\item If the rank-$w'$ data of $\chi_A$ and $\chi_B$ agree for every $w'\mid w$, then all the twisted Gauss
sums over $E_w$ of $\tilde\chi_A$ and $\tilde\chi_B$, for the additive character $\psi\circ\Tr_{E_w/\F_q}$, agree.
If the rank-$w'$ ideal data agree for every $w'\mid w$, then these twisted Gauss sums generate the same ideals.
\end{enumerate}
\end{lem}

\begin{proof}
(i) As $\N_{L_w/\F_{q^n}}$ is surjective, $\tilde\chi^{q^{wi}}=\tilde\chi$ if and only if $\chi^{q^{wi}}=\chi$,
i.e.\ $n\mid wi$, i.e.\ $n\mid i$; and $\tilde\chi_B=\tilde\chi_A^{q^{wi}}$ implies $\chi_B=\chi_A^{q^{wi}}$. (ii) A
twisted Gauss sum of $\tilde\chi$ over $E_w$ is $\cG_w(\chi,\sigma)$ for a character $\sigma$ of $E_w^\times$, as
$\Tr_{E_w/\F_q}\circ\Tr_{L_w/E_w}=\Tr_{L_w/\F_q}$. Let $w'$ be the size of the Frobenius orbit of $\sigma$; then
$w'\mid w$ and $\sigma=\sigma'\circ\N_{E_w/E_{w'}}$ for a character $\sigma'$ of $E_{w'}^\times$ which is regular over
$\F_q$. By transitivity of norms,
$\tilde\chi\cdot(\sigma\circ\N_{L_w/E_w})=\rho\circ\N_{L_w/L_{w'}}$ with
$\rho=(\chi\circ\N_{L_{w'}/\F_{q^n}})\cdot(\sigma'\circ\N_{L_{w'}/E_{w'}})$, and the Hasse--Davenport relation
\cite{BEW1998} gives
\[
 \cG_w(\chi,\sigma)=(-1)^{w/w'-1}\cG_{w'}(\chi,\sigma')^{w/w'}.
\]
So the rank-$w'$ data (respectively ideals) for all $w'\mid w$ determine all twisted Gauss sums of
$\tilde\chi$ over $E_w$ (respectively their ideals; extension of ideals between rings of integers is
injective).
\end{proof}

\begin{thm}\label{thm:ranktwo}
Let $n=r^k$ with $r$ an odd prime, let $\psi$ be any nontrivial additive character of $\F_q$, and let
$w$ be even and prime to $n$ \textup{(}for example $w=2$\textup{)}. If two regular characters $\chi_A,\chi_B$ of
$\F_{q^n}^\times$ have the same rank-$w'$ ideal data for every $w'\mid w$ \textup{(}in particular, if their
rank-$w'$ data agree for every $w'\mid w$\textup{)}, then they are relatively conjugate. In particular the
twisted Gauss sums of ranks one and two, or merely their ideals, determine a regular character up to relative
conjugacy, over every finite field and without any hypothesis on restrictions.
\end{thm}

\begin{proof}
Put $Q=q^w$. By Lemma~\ref{lem:auxtransfer} the lifts $\tilde\chi_A,\tilde\chi_B$ are regular over $E_w=\F_Q$
and, by Lemma~\ref{lem:valdata}(ii) over $E_w$, valuation equivalent. Since $\omega_{L_w}^{(q^{nw}-1)/(q^n-1)}$ is
the Teichm\"uller character of $\F_{q^n}$ composed with $\N_{L_w/\F_{q^n}}$, the lift of the character with fraction $t$
has the same fraction $t$; in particular the fractions $\tilde t_A,\tilde t_B$ are killed by $q^n-1$. We apply
Theorem~\ref{thm:val} over $\F_Q$, in degree $n$, and show that relations (S), (D), and (H) cannot hold for a
non-relative pair; then relation (F) holds and Lemma~\ref{lem:auxtransfer}(i) finishes the proof.

\emph{Relation (S).} $Q=4$ forces $q=2$, and $(2^n+1)\tilde t=0=(2^n-1)\tilde t$ gives $\tilde t=0$, not regular.

\emph{Relation (H).} $Q=9$ forces $q=3$, and $\ell\mid3^n-1$ (as $(3^n-1)\tilde t=0$) contradicts
$3^n\equiv-1\pmod\ell$ (Lemma~\ref{lem:rigidprimes}).

\emph{Relation (D).} Suppose it holds for a non-relative pair. Write $Q=p^{f_w}$ with $f_w=wf$ even. By
Lemma~\ref{lem:nonrel} over $\F_Q$, $(Q-1)/(p^g-1)=r^a$ for a proper divisor $g$ of $f_w$ and some $a\ge1$, and
by Lemma~\ref{geom} $v=f_w/g$ is prime. If $v$ is odd, then $g$ is even, and with $Y=p^{g/2}$
\[
 \frac{Q-1}{p^g-1}=\frac{Y^v-1}{Y-1}\cdot\frac{Y^v+1}{Y+1}
\]
is a product of two integers larger than $1$ whose greatest common divisor divides $\gcd(Y^v-1,Y^v+1)\mid2$;
as the product is $r^a$, both factors are powers of $r$ larger than $1$, and $r$ divides their greatest
common divisor, which is impossible. Hence $v=2$ and $r^a=p^{f_w/2}+1=q^{w/2}+1$, so $q^{w/2}\equiv-1\pmod r$
and the order of $q$ modulo $r$ is even. But a fraction of positive depth has a unit $P$-coordinate, so $r$ divides the order of
$\tilde t$, which divides $q^n-1$, and the order of $q$ modulo $r$ divides the odd number $n$; a
contradiction.
\end{proof}

For the $\F_4$ family of Proposition~\ref{f4counter} a single rank-two twist suffices, in every odd degree.

\begin{prop}\label{prop:onewitness}
Let $n\ge5$ be odd, $q=4$, and let $\theta$ be as in Proposition~\ref{f4counter}. Let $\sigma$ be a character of
order $5$ of $\F_{16}^\times$; it is regular over $\F_4$, as $\sigma^4=\sigma^{-1}\ne\sigma$. Then
$\cG_2(\theta,\sigma)$ and $\cG_2(\theta^{-1},\sigma)$ generate different ideals. More precisely, at a suitable
prime above $2$, normalized by $v(2)=1$, their valuations are $2n-2$ and $2n+2$.
\end{prop}

\begin{proof}
Here $L_2=\F_{2^{4n}}$; put $M'=2^{4n}-1$. As in the proof of Theorem~\ref{thm:ranktwo}, composing with the norms
to $\F_{4^n}$ and to $E_2=\F_{16}$ preserves fractions, so $\cG_2(\theta^{\pm1},\sigma)$ is the Gauss sum over
$L_2$, for $\psi\circ\Tr_{L_2/\F_4}$, of the character with fraction $\pm3a/(2^n+1)+a'/5$, where $3a/(2^n+1)$ is
the fraction of $\theta$ and $a'/5$ that of $\sigma$, with $a$ prime to $(2^n+1)/3$ and $a'$ prime to $5$. As
$n$ is odd, $2^n\not\equiv-1\pmod5$, so $5\nmid2^n+1$, and there is $u\in\U_{M'}$ with $ua\equiv1$ modulo
$(2^n+1)/3$ and $ua'\equiv1\pmod5$. Apply $\phi_u$ (Lemma~\ref{lem:galois}(i) over $L_2$) to both sums; as $v_\fP(\phi_uG)=v_{\phi_u^{-1}\fP}(G)$,
both valuations are then taken at the same prime $\phi_u^{-1}(\fP)$, and we may assume that the fractions are $\pm3/(2^n+1)+1/5$. By Lemma~\ref{lem:stick} over
$L_2$ (with $4n$ in place of $nf$, and $p=2$) the valuations are the binary digit sums $s_2$ of the exponents
\[
 b\pm3(B^3-B^2+B-1),\qquad B=2^n,\quad b=M'/5,
\]
since $3M'/(2^n+1)=3(B-1)(B^2+1)$. The base-$B$ digits of $b$, from the most significant, are
$b_0,b_1,B-1-b_0,B-1-b_1$, where $b_0=\lfloor B/5\rfloor$ and $b_1=\lfloor\gamma B/5\rfloor$ with $\gamma\in\{2,3\}$
the residue of $B$ modulo $5$: by long division the first two digits of $1/5$ are $b_0,b_1$ with remainder
$\gamma^2\equiv4$, so the remaining digits are those of $4/5=1-1/5$. As $B\ge32$, all four digits lie in
$[3,B-4]$, so adding $\pm3(B^3-B^2+B-1)$ changes each digit by $\pm3$ without carries. Each base-$B$
digit is an $n$-bit block, and $s_2(B-1-x)=n-s_2(x)$. With $D(x)=s_2(x+3)-s_2(x-3)$ we get
\[
 s_2\bigl(b\pm3(B^3-B^2+B-1)\bigr)=2n\pm\bigl(D(b_0)-D(b_1)\bigr).
\]
If $n\equiv1\pmod4$, then $B\equiv32\pmod{80}$, $b_0=(B-2)/5\equiv6$, and $b_1=(2B-4)/5\equiv12\pmod{16}$; if
$n\equiv3\pmod4$, then $B\equiv48\pmod{80}$, $b_0=(B-3)/5\equiv9$, and $b_1=(3B-4)/5\equiv12\pmod{16}$. For
$x\equiv6,9,12\pmod{16}$ adding or subtracting $3$ changes only the four lowest bits, and
$D(6)=s_2(9)-s_2(3)=0$, $D(9)=s_2(12)-s_2(6)=0$, $D(12)=s_2(15)-s_2(9)=2$. So the valuations are $2n-2$ and
$2n+2$.
\end{proof}

\section{Degree two}\label{sec:degreetwo}

This section proves Theorem~\ref{thm:n2}. Throughout this section $n=2$, and $q=p^f$ is arbitrary. We keep $\N$, $\Tr$, and $G_\psi$ from the
introduction, and $\fP$, $\omega$, and $v_\fP$ from \S\ref{ss:stickelberger}, and put $M=q^2-1$, $d=q-1$,
$R=q+1$, so that $M=dR$. Nothing from Sections~\ref{sec:gen}--\ref{sec:quadraticaux} is used,
and the letters $x,y,h$ denote integers, not the coordinates of Section~\ref{sec:shared}.

Lemmas~\ref{lem:stick} and~\ref{lem:galois} hold for all $n$. As in
\S\ref{ss:stickelberger}, the characters $\sigma\circ\N$ are the $\sigma_\nu\circ\N=\omega^{-\nu R}$, so by
Lemma~\ref{lem:stick} the valuations of the twisted Gauss sums of $\chi=\omega^{-a}$ are, for every $\psi$,
\begin{equation}\label{profile2}
 v_\fP\bigl(G_\psi(\chi\cdot(\sigma_\nu\circ\N))\bigr)=\frac{s_p([a+\nu R]_M)}{p-1}\qquad(\nu\in\Z/d\Z).
\end{equation}
These are the values $\cV_t(1,\nu)$ of Definition~\ref{def:valdata} in
degree two: no Galois conjugates are used.

\subsection{Coordinates}
\begin{lem}\label{lem:coord2}
\begin{enumerate}[label=\textup{(\roman*)}]
\item The character $\omega^{-a}$ of $\F_{q^2}^\times$ is regular if and only if $R\nmid a$.
\item Every $a\in\Z/M\Z$ with $R\nmid a$ can be written uniquely as
\[
 a\equiv x+yR\pmod M,\qquad 1\le x\le q,\quad y\in\Z/d\Z .
\]
If $y$ is represented by $0\le y\le q-2$, then $0<x+yR<M$, so $[a]_M=x+yR$.
\item In these coordinates, $q(x+yR)\equiv(q+1-x)+(y+x-1)R\pmod M$.
\end{enumerate}
\end{lem}

\begin{proof}
(i) $\omega^{-qa}=\omega^{-a}$ if and only if $M\mid(q-1)a$, that is, $R\mid a$.
(ii) For $0\le y\le q-2$ the integers $x+yR$ with $1\le x\le q$ are the integers strictly between $yR$ and
$(y+1)R$; as $y$ varies they exhaust the integers in $[1,M-1]$ not divisible by $R$, each once, and
$q+(q-2)R=M-1$.
(iii) The difference of the two sides is $qx+qyR-(q+1-x)-(y+x-1)R=(q+1)(x-1)+(q-1)yR-(x-1)R=(q-1)yR$, which
is a multiple of $M$.
\end{proof}

For $1\le x\le q$ and $h\in\Z/d\Z$, represented by $0\le h\le q-2$, put $W_x(h)=s_p(x+hR)$. By Lemma~\ref{lem:coord2}(ii), if $a\equiv x+yR$, then $s_p([a+\nu R]_M)=W_x(y+\nu)$ for every
$\nu\in\Z/d\Z$. So \eqref{profile2} is, up to the factor $p-1$, the cyclic word $W_x$ read from position
$y$.

\subsection{The cyclic word}
Let $h+1$ be the successor of $h$ in $\Z/d\Z$ (that of $q-2$ is $0$), and put
\[
 \Delta_x(h)=\frac{2-\bigl(W_x(h+1)-W_x(h)\bigr)}{p-1}\qquad(h\in\Z/d\Z).
\]
We use the following elementary facts, in which $v_p$ is the $p$-adic valuation of a nonzero integer.

\begin{lem}\label{lem:facts2}
\begin{enumerate}[label=\textup{(\roman*)},ref=\theequation(\roman*)]
\item\label{F1} $s_p(w+1)-s_p(w)=1-(p-1)v_p(w+1)$ for $w\ge0$.
\item\label{F2} $v_p(q-w)=v_p(w)$ for $1\le w\le q-1$.
\item\label{F3} If $u\ne w$ are integers in $[1,q-1]$, then $v_p(u)+v_p(w)\le f-1+v_p(u-w)$.
\item\label{F4} For $1\le x\le q$ and $0\le h\le q-2$,
\[
 W_x(h)=\begin{cases}
 s_p(x+h)+s_p(h),& h\le q-1-x,\\
 s_p(x+h-q)+s_p(h+1),& h\ge q-x.
 \end{cases}
\]
\end{enumerate}
\end{lem}

\begin{proof}
(i) Adding $1$ turns the $v_p(w+1)$ trailing digits $p-1$ of $w$ into $0$ and raises the next digit by one.
(ii) This holds since $v_p(w)<f$.
(iii) By symmetry assume $v_p(u)\le v_p(w)$. If $v_p(u)<v_p(w)$, then $v_p(u-w)=v_p(u)$ and $v_p(w)\le f-1$; if
$v_p(u)=v_p(w)$, this common value is at most $f-1$ and at most $v_p(u-w)$.
(iv) A single base-$q$ carry gives the formula, because $x+hR=(x+h)+hq$ with $x+h\le2q-2$ and $h+1\le q-1$, and
the base-$p$ digit sum of an integer is the sum of the base-$p$ digit sums of its base-$q$ digits.
\end{proof}

\begin{lem}\label{lem:word2}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $W_1=W_q$, so $\Delta_1=\Delta_q$; and $\Delta_1$ takes the value $2f$ at $h=q-2$ and values at most
$f-1$ elsewhere.
\item Let $q\ge3$ and $2\le x\le q-1$, and put $\mu_x=f+v_p(x)+v_p(x-1)$. Then
$\mu_x\le2f-1$, $\Delta_x(h)=\mu_x$ for the two positions $h=q-1-x$ and $h=q-2$, and $\Delta_x(h)<\mu_x$
for all other $h$.
\end{enumerate}
\end{lem}

\begin{proof}
(i) By Lemma~\ref{F4}, $W_1(h)=s_p(h+1)+s_p(h)$ (first case, as $h\le q-2$) and $W_q(h)=s_p(h)+s_p(h+1)$ (second
case, as $h\ge0$). For $0\le h<q-2$, Lemma~\ref{F1} gives $\Delta_1(h)=v_p(h+1)+v_p(h+2)$; one of the two
consecutive integers $h+1,h+2\le q-1$ is prime to $p$, and the other has valuation at most $f-1$. At
$h=q-2$, the successor is $0$, $W_1(q-2)=s_p(q-1)+s_p(q-2)=2f(p-1)-1$ (the digits of $q-1$ are all
$p-1$, and $q-2$ differs from $q-1$ in the last digit only) and $W_1(0)=1$, so $\Delta_1(q-2)=2f$. When
$q=2$ there is a single position, $h=0=q-2$, and the same computation applies.

(ii) The integers $x-1,x$ are consecutive and lie in $[1,q-1]$, so one of them is prime to $p$ and
$\mu_x\le f+(f-1)$. The two cases of Lemma~\ref{F4} are $0\le h\le q-1-x$ and $q-x\le h\le q-2$, and both are
nonempty. We compute $\Delta_x(h)$ by Lemma~\ref{F1}.
\begin{itemize}
\item If $0\le h<q-1-x$, both $h,h+1$ are in the first case, and $\Delta_x(h)=v_p(h+1)+v_p(h+x+1)$; as
$h+1\ne h+x+1$ lie in $[1,q-1]$ and differ by $x$, Lemma~\ref{F3} gives $\Delta_x(h)\le f-1+v_p(x)<\mu_x$.
\item At $h=q-1-x$: $W_x(h)=s_p(q-1)+s_p(q-1-x)=f(p-1)+s_p(q-1-x)$ and $W_x(h+1)=s_p(0)+s_p(q+1-x)$.
Applying Lemma~\ref{F1} twice, $s_p(q+1-x)-s_p(q-1-x)=2-(p-1)\bigl(v_p(q-x)+v_p(q+1-x)\bigr)$, so
$\Delta_x(h)=f+v_p(q-x)+v_p(q-(x-1))=f+v_p(x)+v_p(x-1)=\mu_x$ by Lemma~\ref{F2}.
\item If $q-x\le h<q-2$, both $h,h+1$ are in the second case, and $\Delta_x(h)=v_p(h+2)+v_p(h+x+1-q)$; as
$h+2\le q-1$ and $h+x+1-q\ge1$ differ by $q+1-x\ge2$, and $v_p(q+1-x)=v_p(x-1)$ (Lemma~\ref{F2}),
Lemma~\ref{F3} gives $\Delta_x(h)\le f-1+v_p(x-1)<\mu_x$.
\item At $h=q-2$: $W_x(q-2)=s_p(x-2)+s_p(q-1)$ and $W_x(0)=s_p(x)$. By Lemma~\ref{F1}
twice, $s_p(x)-s_p(x-2)=2-(p-1)\bigl(v_p(x-1)+v_p(x)\bigr)$, so $\Delta_x(q-2)=\mu_x$.
\end{itemize}
The two positions $q-1-x$ and $q-2$ are distinct, as $x\ne1$.
\end{proof}

\begin{lem}\label{lem:align2}
Let $1\le x,x'\le q$ and $y,y'\in\Z/d\Z$. If $W_x(y+\nu)=W_{x'}(y'+\nu)$ for every $\nu\in\Z/d\Z$, then
\[
 (x',y')=(x,y)\qquad\text{or}\qquad(x',y')=(q+1-x,\;y+x-1).
\]
\end{lem}

\begin{proof}
Put $\tau=y'-y$. The hypothesis says $W_{x'}(h+\tau)=W_x(h)$, hence $\Delta_{x'}(h+\tau)=\Delta_x(h)$, for all
$h$; so $\Delta_x$ and $\Delta_{x'}$ have the same maximum, and the positions where $\Delta_{x'}$ attains it are
the translates by $\tau$ of those for $\Delta_x$. Call $x$ an \emph{endpoint} if $x\in\{1,q\}$. By
Lemma~\ref{lem:word2}, the maximum of $\Delta_x$ is $2f$ if $x$ is an endpoint and at most $2f-1$ otherwise,
so $x$ and $x'$ are both endpoints or both not.

\emph{Endpoints.} Then the maximum $2f$ is attained only at $q-2$, for $x$ and for $x'$, so $\tau=0$ and
$y'=y$. Either $x'=x$, or $\{x,x'\}=\{1,q\}$; in the latter case $x'=q+1-x$, and $x-1\in\{0,q-1\}$ is
$\equiv0\pmod d$, so $y'=y+x-1$. This is the first, respectively the second, alternative.

\emph{Interior.} Now $2\le x,x'\le q-1$, and
$\{q-1-x,\,q-2\}+\tau=\{q-1-x',\,q-2\}$ in $\Z/d\Z$. If $q-2+\tau=q-2$, then $\tau=0$ and
$x\equiv x'\pmod d$; as $x,x'\in[2,q-1]$, a set of $q-2$ consecutive integers, $x'=x$. Otherwise
$q-1-x+\tau=q-2$ and $q-2+\tau=q-1-x'$, so $\tau=x-1$ and $x'\equiv2-x\equiv q+1-x\pmod d$; as
$q+1-x\in[2,q-1]$, we get $x'=q+1-x$ and $y'=y+x-1$. (When both cases are possible, both alternatives
describe the same pair.)
\end{proof}

\subsection{The theorem}
\begin{thm}\label{thm:n2}
Let $q=p^f$ be any prime power, let $\psi$ be a nontrivial additive character of $\F_q$, let $\fP$ be any
prime of $\Q(\zeta_{p(q^2-1)})$ above $p$, and let $\chi_A,\chi_B$ be regular characters of
$\F_{q^2}^\times$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\chi_B=\chi_A$ or $\chi_B=\chi_A^q$.
\item $G_\psi(\chi_A\cdot(\sigma\circ\N))=G_\psi(\chi_B\cdot(\sigma\circ\N))$ for every character $\sigma$ of
$\F_q^\times$.
\item For every $\sigma$, the principal ideals generated by $G_\psi(\chi_A\cdot(\sigma\circ\N))$ and
$G_\psi(\chi_B\cdot(\sigma\circ\N))$ coincide.
\item $v_\fP\bigl(G_\psi(\chi_A\cdot(\sigma\circ\N))\bigr)=v_\fP\bigl(G_\psi(\chi_B\cdot(\sigma\circ\N))\bigr)$ for
every character $\sigma$ of $\F_q^\times$.
\end{enumerate}
No hypothesis on the restrictions of $\chi_A,\chi_B$ to $\F_q^\times$ is made, and the valuations in
\textup{(iv)} do not depend on $\psi$.
\end{thm}

\begin{proof}
(i)$\Rightarrow$(ii): $\chi_A^q\cdot(\sigma\circ\N)=(\chi_A\cdot(\sigma\circ\N))^q$, and
Lemma~\ref{lem:galois}(ii) applies. (ii)$\Rightarrow$(iii)$\Rightarrow$(iv) is clear; the valuations do not
depend on $\psi$ by Lemma~\ref{lem:galois}(iii).

(iv)$\Rightarrow$(i): Write $\chi_A=\omega^{-a}$ and $\chi_B=\omega^{-b}$, so $R\nmid a$ and $R\nmid b$
(Lemma~\ref{lem:coord2}(i)), and $a\equiv x+yR$, $b\equiv x'+y'R$ as in Lemma~\ref{lem:coord2}(ii). By
\eqref{profile2}, (iv) says $W_x(y+\nu)=W_{x'}(y'+\nu)$ for all $\nu$. By Lemma~\ref{lem:align2}, either $(x',y')=(x,y)$, so that
$b\equiv a$ and $\chi_B=\chi_A$, or $(x',y')=(q+1-x,y+x-1)$, so that $b\equiv qa\pmod M$ by
Lemma~\ref{lem:coord2}(iii) and $\chi_B=\chi_A^q$.
\end{proof}

\begin{rem}\label{rem:n2}
Only the valuations at one prime are used, without Galois conjugates: the one or two maximal positions of
$\Delta_x$ locate $y$ and determine $x$ up to $x\leftrightarrow q+1-x$, that is, up to relative Frobenius.
Through Green's parametrization and Nien's formula \cite{Nien2017}, (iii)$\Rightarrow$(i) is an ideal-theoretic $2\times1$ converse theorem for cuspidal
representations of $\mathrm{GL}_2(\F_q)$ without a hypothesis on central characters; over prime fields
the ideal form is also in \cite[Corollary~7.3]{LiYuan2026}, and the form with valuations at one prime in
\cite[Lemma~4.1]{LiYuan2026}.
\end{rem}

\section{\texorpdfstring{Proof of Theorem~\ref{thm:A}}{Proof of Theorem A}}\label{sec:proofA}\label{ss:proofA}
Let $n$ be prime and let $\chi_A,\chi_B$ be regular and not relatively conjugate. Part (i) is
Theorem~\ref{thm:n2}. For (ii)--(iv) let $n=r$ be odd, so $k=1$; recall that equality of the ideals of the
twisted Gauss sums for all $\sigma$ is equality of the twisted valuation data (Lemma~\ref{lem:valdata}(ii)).
(ii) is Corollary~\ref{fields}(ii). (iii) For $q\ne4$ this is Corollary~\ref{fields}(iii). For $q=4$ and
$n\ge5$ such pairs are given by Proposition~\ref{f4counter} with trivial restrictions, and by
\cite[Proposition~1.4]{LiYuan2026} with any prescribed restriction. For $q=4$ and $n=3$ the conclusion of (ii)
holds: by Theorem~\ref{thm:val} and the proof of Corollary~\ref{fields}(iii), a non-relative pair with
equal restrictions and equal twisted valuation data would lie in $\cC$, one character in each of its two relative
orbits, which have different restrictions. (iv) For $k=1$, relation (D) is the description of descent coincidences after
Theorem~\ref{thm:A}: the only depth is $j=1$; $x$ is a unit modulo $P$
exactly when the $n$-primary part has order $P$; and $\ord_m(q)=1$ means $m\mid\gcd(d,S)=1$, that is, $y=0$, which
says that the prime-to-$n$ part is killed by $d$, that is, is of the form $\sigma\circ\N$. By
Theorem~\ref{main}, relation (S) or (D) holds, and in relation (D) Lemma~\ref{lem:nonrel} with $a\le j\le k=1$
gives $(p^f-1)/(p^g-1)=n$. The converse is Theorem~\ref{main}, and the existence is Corollary~\ref{fields}(i)
and its proof (for descent coincidences, the fractions $1/(nd)$ and $p^g/(nd)$, of depth one).

For the remarks after Theorem~\ref{thm:A}, let $\chi_A,\chi_B$ be a non-relative descent coincidence; relatively conjugate characters have the same restriction to $\F_q^\times$. If $q\ne4$,
$\chi_B$ lies in the canonical class of $\chi_A$ (Theorem~\ref{main}), so it is relatively
conjugate to $\chi_A^{p^{gi}}$ for some $0<i<f/g$, and the proof of Corollary~\ref{cor:classsize} shows that
$\chi_A^{p^{gi}}/\chi_A$, hence $\chi_B/\chi_A$, restricts to a character of the cyclic group $\F_q^\times$ of
exact order $r^\kappa=n$ (as $1\le\kappa\le j\le k=1$), whose kernel is the group of $n$-th powers. If $q=4$, a
descent coincidence needs $r\mid d=3$, so $n=3$; the pair has equal canonical twisted Gauss sums
(Theorem~\ref{main}), so by the example in \S\ref{ss:primedeg} one of
$\chi_A,\chi_B$ is relatively conjugate to $\chi_7$ and the other to $\chi_{14}$; so $\chi_B/\chi_A$ restricts to
$\chi_{14}/\chi_7=\chi_7$ or to its inverse, of exact order $3$ on $\F_4^\times$. For $q=4$ and $c\ne1$, $c$
generates $\F_4^\times$, so $\chi_A(c)=\chi_B(c)$ means equal restrictions. \qed

\begin{rem}[Conjecture~2.5 of Nien--Zhang]\label{rem:conj25}
Let $r$ be a prime divisor of $n\ge2$, put $E=\F_{q^{n/r}}$ and $Q=|E|$, and let $\psi_E$ be a nontrivial
additive character of $E$. To a character $\chi$ of $\F_{q^n}^\times$ regular over $\F_q$
\cite[Definition~2.1]{NienZhang2021}, \cite[Conjecture~2.5]{NienZhang2021} attaches a cuspidal representation
$\pi_\chi$ of $\mathrm{GL}_r(E)$ and predicts that the gamma factors $\gamma(\pi_\chi\times\sigma,\psi_E)$, $\sigma$ a
character of $E^\times$, determine $\pi_\chi$ ($\psi_E$ is not specified). By Nien's formula
\cite{Nien2017}, \cite[Theorem~3.7]{NienZhang2021} over $E$, $\gamma(\pi_\chi\times\sigma,\psi_E)$ is a factor
depending only on $\sigma$, $Q$, and $r$ times the twisted Gauss sum over $E$ of $\chi^{-1}$ by $\sigma^{-1}$; so,
as in the introduction, we may replace the gamma factors by the twisted Gauss sums over $E$ of $\chi$. A
character regular over $\F_q$ is regular over $E$, of degree $r$, as $\chi^{Q^i}=\chi^{q^{(n/r)i}}\ne\chi$ for
$0<i<r$. So
Conjecture~2.5 for $(q,n,r)$ and $\psi_E$ is Conjecture~2.6 over $E$ in degree $r$, for $\psi_E$,
restricted to characters regular over $\F_q$, and Theorem~\ref{thm:A} over $E$ gives the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $r=2$, or if $r$ is odd, $E\ne\F_4$, and $(Q-1)/(p^g-1)\ne r$ for every proper divisor $g$ of $[E:\F_p]$, then
Conjecture~2.5 holds for $(q,n,r)$ and every $\psi_E$, by Theorem~\ref{thm:A}(i) and~(iv) and
Theorem~\ref{thm:Cc}. By Proposition~\ref{prop:excfields} this includes every $E$ with $Q>(r-1)^2$, in
particular every $E$ if $r^2\mid n$, as then $Q\ge2^{n/r}\ge2^r>(r-1)^2$.
\item If $r$ is odd and $E$ is not as in \textup{(i)}, then Conjecture~2.5 fails for $(q,n,r)$ and the canonical
additive character $\psi_E=\psi_0\circ\Tr_{E/\F_q}$ of $E$, and if $E=\F_4$ and $r\ge5$ it fails for every $\psi_E$.
Indeed, the pairs over $E$ of Proposition~\ref{f4counter} and of the proof of Theorem~\ref{thm:A}(iv) consist of
characters regular over $\F_q$: a character of order $o$ regular over $E$ is regular over $\F_q$ if and only
if $n/r\mid\ord_o(q)$, as $\ord_o(Q)=\ord_o(q)/\gcd(\ord_o(q),n/r)$; for the descent pairs $Q-1\mid o$, so
$n/r=\ord_{Q-1}(q)$ divides $\ord_o(q)$; and for the pairs of Proposition~\ref{f4counter} with $q=2$ (so
$n=2r$), $o=(2^r+1)/3\ge11$ and $2^r\equiv-1\pmod o$, so $\ord_o(2)=2r$.
\end{enumerate}
\end{rem}

\bibliographystyle{amsalpha}
\newcommand{\etalchar}[1]{$^{#1}$}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}